\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,68,103}
\usepackage[colorlinks,allcolors=ink,pdftitle={Unlabeled Projective Line Reconstruction and Error Correction}]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\OO}{\mathcal O}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\cC}{\mathcal C}
\newcommand{\tr}{^{\mathsf T}}
\title{\bfseries Unlabeled Projective Line Reconstruction\\and Error Correction}
\author{Ayu Tukimiya}\date{}
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
We study unordered images of $n$ free spatial lines taken by independent
unknown, uncalibrated projective cameras. With complete noiseless data,
the least number of views for generic recovery of the matching, scene
and cameras is $q_n=\lfloor(4n-15)/(2n-11)\rfloor+1$ for $n\ge6$.
If an adversary replaces up to $t$ whole images, the sharp threshold
for scene recovery is $q_n+2t$. For $n\ge9$ we also give each
spatial line a budget of $b\ge1$ substitutions across the remaining
images.
The threshold becomes $(n+1)b+2+2t$ for every per-image limit
from one to $n$. With substitutions alone, one view
below the threshold at most two scenes are possible. If two occur,
they differ in one line and all explanations agree on the cameras.
Even when the scene is unique, the cameras can be ambiguous.
We give the sharp maximum number of camera disagreements as a
function of the per-image limit. The results hold over both the
complex and real numbers. For three views with unknown deletions and known $n\ge10$,
assuming each line appears at least once, camera uniqueness tolerates
$n-10$ missing observations and full uniqueness tolerates $\min(1,n-10)$.
\end{abstract}

\section{Introduction}
Take 22 photographs of nine spatial lines with unknown cameras.
In each photograph an adversary can replace up to two image lines, with
each spatial line targeted at most twice in total. Neither the
correspondences nor the locations of the errors are given. For
general scenes and cameras these photographs determine the scene.
Yet a second explanation can change nine of the cameras, and adding
arbitrarily many clean photographs need not resolve the ambiguity.

The same count of 22 views arises from a different error budget.
Replacing nine whole photographs requires 22 views for guaranteed
scene recovery. If instead each spatial line can be targeted only
once, 12 views suffice, however the nine substitutions are distributed.
Only three photographs may remain intact, and those three alone
cannot guarantee recovery.

To see the difficulty, fix an order in the first of three images of
nine lines. For general complex data, all $(9!)^2$ matchings in the
other two images work, each with 36 reconstructions. All matchings can
even coexist on a real open set. A fourth general view resolves the
ambiguity. In the twelve-view example it is the surviving lines in
the damaged photographs that supply the missing information. At
eleven views, two explanations can still agree on all cameras and
eight spatial lines while differing on the ninth.

How much of a general scene can a different scene reproduce when it
may choose new cameras and new assignments? We first bound the number
of complete images the scenes can share. We then use partial matches
to locate the one spatial line on which an ambiguity can persist.

\paragraph{Model.}
Let $H=\PP((\CC^3)^*)$ be the plane of image lines. A world
$L=(L_1,\ldots,L_n)$ consists of two-dimensional subspaces of $\CC^4$.
A camera $C$ is a $3\times4$ matrix of rank three up to nonzero scale.
A view is \emph{valid} if $C|_{L_i}$ has rank two for every $i$ and the
$n$ projected lines are distinct. For a basis $u_i,v_i$ of $L_i$ the
image line has coordinates $[Cu_i\times Cv_i]$. A complete observation
is the unordered set of these lines. Views are indexed. A realization
uses every observation exactly once in its view. We quotient by
\[
 (L_i,C_j)\longmapsto (G L_i,C_jG^{-1}),\qquad G\in\PGL_4,
\]
and by a common renaming of the lines. A \emph{world} considered alone
has the corresponding equivalence up to projectivity and renaming.
The image coordinates are given. We impose no incidence constraints,
common calibration, depth signs, field of view or noise model.

\paragraph{Generic guarantees.}
For each fixed finite problem size, a guarantee holds on a nonempty
Zariski open set of the original generating parameters. It must hold
against \emph{all} valid competing explanations, including special ones.
Over $\RR$ we restrict to real generators outside a proper algebraic
exceptional set and ask for real reconstruction. Sharpness means that
no such open set can support the guarantee for a smaller number of views.
A Euclidean open set of failures already suffices to disprove a real
generic guarantee.

\begin{theorem}[Complete views]\label{th:main}
For $n\ge6$ put
\begin{equation}\label{eq:q}
 q_n=\left\lfloor\frac{4n-15}{2n-11}\right\rfloor+1,\qquad k_n=q_n-1.
\end{equation}
At $m\ge q_n$ generic complete views determine the correspondence,
world and cameras uniquely. Below $q_n$ even the world has no generic
uniqueness guarantee with the correct correspondence supplied.
Over $\CC$ every one of the $(n!)^{m-1}$ matchings is realizable for
general data below the threshold, for $m\ge1$.
\end{theorem}

\begin{theorem}[Whole-image errors]\label{th:errors}
An adversary who sees the original sequence may replace at most $t$ of
the $m$ sets by arbitrary images at the same indices. The sharp generic
condition for unique world recovery over either field is
\begin{equation}\label{eq:errors}
                         m\ge q_n+2t .
\end{equation}
Maximum consensus attains this bound. The correspondence and cameras
of all unchanged views are then determined relative to the recovered world.
\end{theorem}

\begin{table}[ht]
\centering
\begin{tabular}{@{}ccclcc@{}}
\toprule
$n$ & $4n-15$ & $2n-11$ & Ordered fiber at $k_n$ views & $q_n$ & $q_n+2$\\
\midrule
6 & 9 & 1 & finite, multiple & 10 & 12\\
7 & 13 & 3 & dimension 1 & 5 & 7\\
8 & 17 & 5 & dimension 2 & 4 & 6\\
9 & 21 & 7 & 36 simple points & 4 & 6\\
$\ge10$ & $4n-15$ & $2n-11$ & dimension 7 & 3 & 5\\
\bottomrule
\end{tabular}
\caption{General complex fibers modulo projective change of world coordinates.
The last two columns give the view counts for zero and one whole-image replacement.}
\label{tab:threshold}
\end{table}

There are $4n-15$ world parameters after taking the quotient and
$2n-11$ image coordinates per view in excess of the camera parameters.
The expression in \eqref{eq:q} is the first integer giving a strict
surplus of constraints. A parameter count alone says little about their
independence or the number of inverse branches. In particular, the
strict inequality in the two balanced cases needs proof.

\paragraph{Error models.}
A substitution replaces an image line by an arbitrary line. In the
line model each spatial line is charged at most $b$ times over the
sequence and each view admits at most $c$ substitutions, $1\le c\le n$.
The world thresholds in Table~\ref{tab:models} are independent of $c$.
Camera uniqueness on the recovered world holds for $2c<n-5$ and can
fail for $2c\ge n-5$ when $b\ge1$ and $n\ge9$
(Theorem~\ref{th:cameras}). The mixed model also permits $t$
whole-image replacements, exempt from the line limits.
Locations and assignments are unknown. Received images may contain
repetitions. We specify the assignment rules in Section~\ref{sec:line-errors}.

\begin{table}[ht]
\centering
\begin{tabular}{@{}llcl@{}}
\toprule
Allowed errors & Range & Least $m$ & Result\\
\midrule
None & $n\ge6$ & $q_n$ & Theorem~\ref{th:main}\\
Whole images & $n\ge6$ & $q_n+2t$ & Theorem~\ref{th:errors}\\
Individual lines & $n\ge9,\ b\ge1$ & $(n+1)b+2$ & Theorem~\ref{th:line-errors}\\
Both & $n\ge9,\ b\ge1$ & $(n+1)b+2+2t$ & Corollary~\ref{cor:mixed}\\
\bottomrule
\end{tabular}
\caption{Minimum number of views for generic world recovery over
either field. Both rows involving line substitutions hold for every
$1\le c\le n$. When $b=0$ only the whole-image budget applies.}
\label{tab:models}
\end{table}

\paragraph{From matched lines to unknown assignments.}
Spetsakis and Aloimonos \cite{SA87} studied the recovery of motion and
structure from line correspondences in three views. Hartley
\cite{H94,Hartley} developed a linear method for uncalibrated projective
reconstruction. Thirteen matched lines suffice to determine the 27
tensor entries up to scale by linear equations. Our three-view result
uses the nonlinear constraints on those entries and allows every
image to arrive in an independent order.

With the matching supplied, Larsson, {\AA}str\"om and Oskarsson
\cite[Sec.~7.1, footnote~4]{Larsson} reported 36 solutions for nine
lines in three views. Kiehn, Ahlb\"ack and Kohn
\cite[Sec.~5 and supplementary material, pp.~21, 24 of arXiv v2]{PLMP}
classify projective point-line minimal problems with complete visibility.
Their tables give 36 for this case and 114 for six lines in nine views.
They use numerical monodromy and report additional Gr\"obner basis
checks for up to four views. Our six-line proof uses two regular real
lifts and does not depend on the exact nine-view degree.

Unknown assignments also arise when one side of the imaging
problem is given. Brown, Windridge and Guillemaut \cite{BrownLines}
estimate a calibrated pose from a known three-dimensional model
and unmatched image features, including lines. Their global
optimization problem concerns a single pose. Our fixed-world
question asks how many cameras can change simultaneously while
respecting a common budget for each spatial line.

Wagner \cite[Prop.~2.2]{Wagner} describes unlabeled image points
for fixed cameras by taking unions over permutations in ordered
coordinates. In a linear setting, Tsakiris and Peng \cite{HS} study
identifiability on a subspace under finitely many linear transformations.
Here the permutations act on a nonlinear image variety, and each
point of that variety may itself have several reconstructions.
Both the assignments and the fibers must therefore be controlled.

\paragraph{Other forms of unlabeled recovery.}
For known random linear measurements, Unnikrishnan, Haghighatshoar
and Vetterli \cite{UHV} give a uniform recovery guarantee under
unknown ordering. Peng and Tsakiris \cite{PTNoise} treat subspace
arrangements and establish local stability under noise in the
single-subspace case. A closer analogue of our permutation action
occurs in unlabeled principal component analysis \cite{UPCA}.
Each column of a generic low-rank matrix can be permuted independently,
and a common row permutation remains unobservable. In our problem
the columns are views and the constraint is joint realizability by
projective cameras. A geometric precedent for allowing even the
competing incidence pattern to vary is generic unlabeled global
rigidity \cite{GTT}, where the data are unordered edge lengths.

\paragraph{Contributions and proof strategy.}
Theorem~\ref{th:main} treats all $n\ge6$ with both the cameras and
the scene unknown. Two questions drive the proof. Which independent
permutations preserve the ordered image variety? How many reconstructions
remain once the order is fixed? For six and nine lines a new view separates
finitely many competing worlds by their one-view varieties
(Sections~\ref{sec:world}, \ref{sec:six} and \ref{sec:nine}).
For seven and eight lines, varying one camera reveals how the conormal
spaces of the other images change. This rules out a competing branch
whose world varies with the cameras (Section~\ref{sec:conormal}).
For ten or more lines, a commutator argument yields a stronger
recognition statement. Even the subsets of ten observations chosen
independently in three images must come from the same ten lines
(Proposition~\ref{prop:ten}).

Over the reals we construct an open set on which all three-view
matchings coexist for nine lines and deduce the eight-line case
(Proposition~\ref{prop:real}). For error correction we construct two
inequivalent worlds sharing $q_n-1$ ordered images while meeting
separately prescribed generic conditions on both generators
(Lemma~\ref{lem:two-worlds}). This gives the geometric lower bound
needed for Theorem~\ref{th:errors}. For individual substitutions
we use the total budget to find views with enough common projections
to constrain competing worlds. Three such views usually suffice for
the initial dimension bound. One exceptional case uses four. Once
$n-1$ lines agree, a weighted count gives the threshold and its
equality cases. With the world fixed, the distinction between five
and six common projections governs the camera ambiguity.
Finally, Theorem~\ref{th:missing}
separates camera uniqueness from full reconstruction when the
visibility pattern itself is unknown.

The \href{https://github.com/satoof2/unlabeled-line-reconstruction}{Lean library}
accompanying this paper includes the sharp thresholds and their
lower bounds. The \hyperref[sec:lean]{formal verification section}
links each result to its proof and specifies the assumptions used
for decoding.

\section{Ordered images and competing reconstructions}\label{sec:ordered}
Let $Y_n=H^n$. Write $f_{n,m}$ for the ordered observation map on
the valid open subset of $\Gr(2,4)^n\times(\PP^{11})^m$ and set
\[
 V_{n,m}=\overline{\im f_{n,m}}\subset Y_n^m,\qquad
 D_L=\overline{\{f_{n,1}(L,C):C\text{ valid}\}}\subset Y_n .
\]
We use Zariski closure. These varieties are irreducible, and the
constructible images contain dense open subsets of their closures.
The same statements hold after restricting the source to any dense open.
Validity matters at exceptional points, particularly in scoring errors.

Let $\Gamma_m=(S_n)^m$ permute line positions independently in each
view and let $\Delta S_n$ be the diagonal subgroup. Every element of
$\Delta S_n$ preserves $V_{n,m}$. For $g\in\Gamma_m$ a general ordered
input $h\in V_{n,m}$ admits $gh$ as an actual ordered realization if
and only if $gV_{n,m}=V_{n,m}$. Indeed, in the unequal case
$V_{n,m}\cap g^{-1}V_{n,m}$ is proper by irreducibility and equality of
dimensions. In the equal case intersect the open set of realizable inputs
with its inverse translate. We can do so simultaneously for the finite
group. Thus the group statement to be proved is
\begin{equation}\label{eq:stab}
 \Stab_{\Gamma_m} V_{n,m}=
 \begin{cases}\Gamma_m&m<q_n,\\ \Delta S_n&m\ge q_n.\end{cases}
\end{equation}
Even when the stabilizer is diagonal, the fiber for the identity
permutation could contain several projective classes. We address this
second question explicitly in each case.

\begin{lemma}[Two views and the projective action]\label{lem:two}
For any fixed pair of cameras with distinct centers, a general pair of
image lines lifts to a unique line. For $n\ge6$, general ordered two-view
data have a seven-dimensional family of reconstructions modulo projectivity.
A projectivity preserving two cameras of distinct centers is the identity.
\end{lemma}
\begin{proof}
The back-projection of $x$ is the plane with equation $C\tr x$.
Each of two general planes avoids the other center. Their intersection
is the required line. This gives a rational inverse on an open set,
independently for each line. A projectivity preserving both cameras acts
on their dual row spaces by scalars which agree on the intersection.
The spaces span the dual world, proving triviality. A general pair of
ordered images cannot come from coincident centers, since then a plane
homography would relate the images and its orbit has dimension at most
eight, less than $2n$. Thus the two cameras can vary in an open set of
dimension 22 and the orbit removes 15. The construction also works locally
over $\RR$.
\end{proof}

\begin{lemma}[Control of all lifts]\label{lem:generic}
Suppose $m\ge2$ and $\dim V_{n,m}=4n+11m-15$. Above a general point
there are finitely many projective classes of valid ordered lifts.
Any prescribed finite list of invariant generic open conditions on
the generators holds for every such lift.
\end{lemma}
\begin{proof}
The projection to any two views is dominant by Lemma~\ref{lem:two}.
We may exclude homographically related pairs, also after permutations.
Every remaining lift has a free projective orbit of dimension 15.
An invariant proper closed subset of the source has dimension at most
$4n+11m-1$, so its image on this locus has dimension at most
$4n+11m-16$. The general fiber has dimension 15. Each orbit is locally
closed, irreducible and open in its closure, which must be a component
of that fiber. Two disjoint orbits cannot both be dense open in the
same component. This proves finiteness.
\end{proof}

We will apply this argument also to invariant constructible exceptions
with proper closure. When a normalized chart has only finitely many
choices, the union of the exceptional loci from its choices still has
smaller dimension. Over $\RR$, the source has Zariski dense real points
by its affine charts. Once an ordered equivalence between two real lifts
is unique over $\CC$, conjugation fixes it. Dividing a representative
matrix by a nonzero entry yields a real matrix. This observation will
justify descent in every uniqueness assertion.

\section{Recovering a world from its one-view variety}\label{sec:world}
The variety $D_L$ is the line resectioning variety of a fixed
configuration. Connelly and Shehu \cite[Def.~2.3 and Thm.~2.4]{Resection}
include generic incidence rank 11 in their general-position hypotheses
and identify the vanishing ideal by saturation. We derive that rank
directly for six general lines. The key inverse question here is
whether two different configurations can give the same variety.

\begin{prop}\label{prop:world}
For a general ordered world of $n\ge6$ lines, $D_L$ has dimension 11
and trivial permutation stabilizer. It determines $L$ among general
ordered worlds up to projectivity. Given this world, a general unordered
view determines its assignment and camera uniquely.
\end{prop}
\begin{proof}
We first treat six lines. Stack the following pairs of rows into a square
matrix, using row-major camera coordinates.
\[
 R_L(h)=\left[\begin{matrix}h_i\tr\otimes u_i\tr\\ h_i\tr\otimes v_i\tr\end{matrix}\right]_{i=1}^6,
 \qquad F_L(h)=\det R_L(h).
\]
Incidence gives $F_L=0$ on $D_L$.
For each perfect matching of the six indices assign the three standard
coordinate vectors to the three pairs, repeating a vector within a pair.
The determinant then equals
\begin{equation}\label{eq:matching}
 \prod_{\{i,j\}\text{ in the matching}}g_{ij},\qquad
 g_{ij}=\det[u_i,v_i,u_j,v_j].
\end{equation}
Exchanging row pairs has positive sign. In particular the polynomial is
nonzero and has degree two in each block.

\smallskip\noindent\emph{The whole determinant hypersurface.}
General lines are pairwise skew and no five have a common transversal.
Indeed a transversal has four parameters and meeting it imposes a divisor
condition independently on each line. Every component of $F_L=0$
has dimension 11. We bound the dimension of images admitting an invalid
nonzero kernel matrix.
\begin{itemize}
\item At rank three, two skew lines cannot have the same uncollapsed
image since they would lie in one back-projection plane. A failure
of validity therefore requires a collapsed line. Choose its index
from the six possibilities. The center moves on that line in one
dimension and misses the other five. For fixed center the camera is
a projective isomorphism from the projectivized quotient by the center
to the image plane, giving $\dim\PGL_3=8$ parameters. The assigned
line through the collapsed point adds one, for a total of ten.
\item At rank two, count the image tuples directly. Every world line
disjoint from the kernel line maps onto the same image line. Unless
the kernel is a world line, at most four world lines meet it.
For each possible set of exceptional indices, allow their image lines
to be arbitrary. The common line and those four entries take at most
$2+4\cdot2=10$ parameters. This bound already covers every choice of
kernel. If the kernel equals one world line, the other five images
coincide and the bound drops to $2+2=4$.
\item At rank one the kernel plane contains at most one world line.
The remaining image lines pass through a common point. Choosing the
point, five members of its pencil and one arbitrary image line gives
at most $2+5+2=9$ parameters.
\end{itemize}
Thus each component is generically valid and irreducibility of the
camera space gives $V(F_L)=D_L$. The general camera fiber is finite
and is open in a projectivized linear kernel. Hence $\rank R_L=11$
there and the camera is unique. For a left null vector $w$ choose a
nonzero pair $(w_{i1},w_{i2})$. By the adjugate formula the differential
in block $i$ is proportional by a nonzero factor to
$\delta h_i\tr C(w_{i1}u_i+w_{i2}v_i)$. This is nonzero since the
restriction of $C$ is injective. The equation is reduced, so equality
of the hypersurfaces implies proportionality of the determinants.

\smallskip\noindent\emph{Separating worlds.}
With a volume form fixed, the wedge pairing on $\bigwedge^2\CC^4$
is nondegenerate and symmetric. The $g_{ij}$ are its Gram entries on
$p_i=u_i\wedge v_i$. Every invertible symmetric zero-diagonal matrix
of size six arises this way by congruence of forms, since nonzero
isotropic bivectors in dimension four are decomposable. Thus the
fifteen off-diagonal weights can vary freely on an open set.

If two determinants are proportional, the ratios $b_{ij}$ of the
weights satisfy for distinct indices
\[
 b_{ij}b_{kl}=b_{ik}b_{jl}=b_{il}b_{jk}
\]
by completing each pairing with the same remaining edge. Taking
$a_1^2=b_{12}b_{13}/b_{23}$ and $a_i=b_{1i}/a_1$ for $i>1$ gives
$b_{ij}=a_i a_j$. Rescaling the bivectors makes the Gram matrices
equal. General sextuples are bases, so an orthogonal transformation
relates them. The exterior square representation of $\mathrm{SL}_4$
covers $\mathrm{SO}_6$ since it has finite kernel (an element of the
kernel fixes every two-plane), both groups have dimension 15 and
$\mathrm{SO}_6$ is connected. The other component is obtained by
composing with signed complementation of the coordinate bivectors.
This is an isometry of determinant $-1$ and sends a two-plane to
its annihilator under coordinate duality.

Duality can be detected by $F_L$. Specialize the lines to the six
edges of the coordinate tetrahedron and use as camera columns four
planar points with no three collinear. The joining lines give $F_L=0$.
For the dual configuration the edges are complementary. Each candidate
camera column would have to lie on the three sides of a triangle, so
each column is zero. The dual determinant is nonzero. Nonvanishing
at this specialization implies nonvanishing for a general world
and a general camera by polynomiality in local bases. This removes
the second orthogonal component.

\smallskip\noindent\emph{Permutations and larger worlds.}
A permutation fixing the hypersurface scales the vector of matching
products. Its multiplier raised to the order of the permutation equals
one. We exclude ratios of distinct matching products equal to roots of
unity whose orders divide the order of \emph{some element of $S_6$}.
This finite exclusion is open and nonempty by freedom of the weights.
No exclusion of roots of arbitrary order is used. Every matching is
therefore fixed individually. Each edge is the intersection of the
three matchings containing it, so all vertices are fixed.

Projection to any six positions gives precisely the corresponding
six-line variety by properness and density. For two different subsets
these hypersurfaces are generically distinct under any identification.
Vary a line $i$ exclusive to one subset. A ratio in
\eqref{eq:matching} varies as a nonzero constant times $g_{ij}/g_{ik}$,
which is nonconstant since a line can meet $L_j$ and miss $L_k$.
The other hypersurface stays fixed. Hence a stabilizing permutation
preserves every six-subset, forcing the identity for $n>6$.

Finally a projectivity fixing five general lines individually is trivial.
Use complementary first and second two-planes and the graph of the
identity as the third. The remaining action is simultaneous conjugation
on the graph matrices. Two general matrices have only scalar common
centralizer, as seen by diagonalizing one. Consequently the projectivities
obtained on sextuples sharing the first five lines agree. Camera
uniqueness follows from any six lines. A general point avoids all
intersections of $D_L$ with its distinct permuted copies, giving assignment
uniqueness as well.
\end{proof}
\section{Six lines and the extra view}\label{sec:six}
The next argument will also apply to nine lines. Its premise involves
the ordered map only.
\begin{lemma}[Separation by a view]\label{lem:extra}
Suppose $k\ge2$, $4n-15=k(2n-11)$, and $f_{n,k}$ is dominant.
Then a general $(k+1)$-view sequence is uniquely reconstructible
with unknown correspondences.
\end{lemma}
\begin{proof}
The first $k$ images are general in the ambient product. Each ordering
gives finitely many classes by Lemma~\ref{lem:generic}. For all orderings
simultaneously, their worlds and their individual views satisfy
Proposition~\ref{prop:world}. In particular two different candidates,
with first image order fixed, have different unordered worlds. Indeed,
after identifying their worlds, each image forces its assignment and
camera, and the first fixes the common naming.

Condition on the first $k$ generators and let $L$ be the true world.
For every different candidate $M$ and every renaming $\sigma$,
$D_L\cap\sigma D_M$ has dimension at most ten by
Proposition~\ref{prop:world}. A general next camera on $L$ avoids
this finite union. This conditional argument excludes a constructible
bad locus of smaller dimension in the full source, since over the
general prefix the bad choices have dimension at most ten in the
eleven-dimensional camera space. On $L$ the last view has a unique
assignment and camera.
\end{proof}

\begin{prop}\label{prop:six}
The map $f_{6,9}$ is dominant and generically finite modulo
projectivity. There exists a nonempty Euclidean open set of real
ordered nine-view inputs with two regular lifts having inequivalent
unordered worlds.
\end{prop}
\begin{proof}
We give an integer witness. Write bases as two rows. Take the two
coordinate two-planes and the four row spaces $[I_2\mid T]$ with
\[
 T=I_2,\quad
 \begin{pmatrix}1&4\\-1&4\end{pmatrix},\quad
 \begin{pmatrix}-1&4\\-4&-2\end{pmatrix},\quad
 \begin{pmatrix}3&-4\\-2&2\end{pmatrix}.
\]
Call this world $A$ and its coordinate annihilator world $B$.
For each of the following vectors $z$, let $k$ be its first nonzero
position and use camera rows $z_k e_i\tr-z_i e_k\tr$ for $i\ne k$
in increasing order. The rows of the array are the nine centers.
\[
 \begin{pmatrix}
 -3&-1&-14&20\\
 -1&-2&-4&0\\
 22&-22&19&-20\\
 -2&-1&-1&0\\
 1&-2&0&-1\\
 -5&-4&-6&4\\
 -5&-14&-8&-15\\
 1&0&2&-2\\
 0&2&-1&10
 \end{pmatrix}
\]
Use these cameras on $A$. For $B$ solve $R_B(h)C=0$ in vectorized
coordinates for the resulting images. Appendix~\ref{app:cert} specifies
the exact checks and supplies integer camera representatives through
the accompanying certificate. The last center uses the second coordinate
as pivot. Both lifts give identical ordered lines and are valid.

To check regularity, differentiate $h_i\tr C u=0$ for both basis
vectors $u$ with the images fixed. The resulting rows act by
\begin{equation}\label{eq:jac}
                h_i\tr(\delta C)u+h_i\tr C\,\delta u .
\end{equation}
As $Cu_i,Cv_i$ are independent, the two functionals on the image
tangent space given by their pairing with $\delta h_i$ are independent.
Thus the matrix in \eqref{eq:jac} has the rank of the imaging
differential, even with redundant basis and scale variables.
Stacking the nine blocks with separate cameras gives rank 108 at
each lift. Finally the extra camera on $A$
\[
 \begin{pmatrix}2&3&4&5\\-1&7&9&-5\\8&7&3&4\end{pmatrix}
\]
gives a view for which $R_B$ is nonsingular at every permutation.
Thus the unordered worlds differ. These nonvanishings persist in
neighborhoods of the two lifts. The real submersion theorem gives
overlapping open images of these neighborhoods. Full rank also proves
complex dominance, and the balanced dimension gives finiteness by
Lemma~\ref{lem:generic}.
\end{proof}

Lemma~\ref{lem:extra} now gives uniqueness at ten views. In particular
the argument needs neither a numerical count of all branches nor a
parity hypothesis in the six-line case.

\section{Seven and eight lines via conormal spaces}\label{sec:conormal}
Here the shorter sequence leaves a positive-dimensional family.
We show that a competing inverse branch at the threshold cannot change
its world when just one true camera moves.

\subsection{Two differential tests}
Work in local complex coordinates modulo $\PGL_4$ as in the last part
of Proposition~\ref{prop:world}. Diagonalize the fourth graph with
distinct eigenvalues and set one off-diagonal entry of the fifth
graph to one using diagonal conjugation. The order of eigenvalues
gives only a finite choice. Cameras have bottom right entry one in
the chart. Write $f_j=f_{n,j}$ here, and let $m$ be the threshold
in the following table. The ranks are established below.
\[
\begin{array}{c|c|c|cc|ccc}
 n&m&\dim\text{ world}&\rank df_{m-1}&\rank df_m&
 d&b&c\\ \hline
 7&5&13&56&68&1&3&2\\
 8&4&17&48&61&2&5&3
\end{array}
\]
The number $d$ is the dimension of the normalized fiber of $f_{m-1}$.
At a general generator with images $h$, define subspaces of
$E_j=T^*_{h_j}Y_n$ by
\[
 N_j=\Ann(\im d_{C_j}h_j),\qquad
 P_j=\operatorname{pr}_j\Ann(\im df_m)\subseteq N_j.
\]
The single camera differential has rank 11, so $\dim N_j=b=2n-11$.
The full conormal projects injectively since the differential on
omitting view $j$ is surjective. Thus $\dim P_j=c=2nm-\rank df_m$.
At a smooth general image $P_j$ is intrinsic to $V_{n,m}$.

For a varying subspace $S\subset E$, we regard its derivative as a
map $S\to E/S$ obtained by differentiating local sections modulo $S$.
The ambient space $E_1$ stays fixed in both tests.
\begin{lemma}\label{lem:tests}
The displayed ranks and the following tests hold generically.
\begin{enumerate}
\item[(A)] Vary only $C_m$. The map to $P_1\in\Gr(c,N_1)$ has
differential of rank at least $d+1$. For eight lines the images
of the resulting maps $P_1\to N_1/P_1$ together span $N_1/P_1$.
\item[(B)] On the fiber fixing the first $m-1$ ordered images, every
nonzero normalized tangent $v$ gives $dN_1(v):N_1\to E_1/N_1$
of rank at least one for seven lines and at least three for eight.
\end{enumerate}
The same statements hold after permuting view indices.
\end{lemma}
\begin{proof}
We describe the certificate in detail since (B) for eight lines
quantifies over a complex projective line of directions.
Let $J_j$ be the matrix of \eqref{eq:jac} for the first $j$ views
in the normalized coordinates. Use $h_i=Cu_i\times Cv_i$ in each
view and keep its third coordinate fixed at its base value in a local
image chart. The image part $U$ of the incidence differential is block
diagonal with rows the first two entries of $(Cu)\tr$ for the two
basis vectors. Its blocks are invertible when the third coordinates
are nonzero. Thus $df_j=-U^{-1}J_j$ with the corresponding blocks.
The inputs in Appendix~\ref{app:cert} give the stated maximal ranks
modulo $p=1\,000\,003$, including each camera rank.

For (A) write $J=J_m$ and normalize a left kernel frame $H_0$ by
$H_0 E=I_c$, where $E$ consists of the last $c$ coordinate columns.
Differentiating gives
\[
 \dot H_0=[-H_0\dot J\ \ 0][J\ E]^{-1}.
\]
Here $\dot J$ includes the change of the cross product representing
the last image. If $R$ is the first $2n$ columns of $H_0$, then
$RU_1$ represents $P_1$, with $U_1$ constant. For a column basis
$K$ of $\ker R$, the matrix $\dot R K$ records the Grassmannian
derivative independently of changes of frame. Flatten each matrix
into a row to measure the rank of the differential. Stacking the
unflattened matrices measures the dimension of the sum of the images.
The nonzero minors in Appendix~\ref{app:cert} give (A).

For (B) take the first camera block $T$ in the first view of
$J_{m-1}$ and a left kernel frame $Z$ of $T$. Differentiate $ZU_1$
along $v\in\ker J_{m-1}$ and restrict to the columns of $U_1^{-1}T$,
which span the annihilator of $N_1$. Since $ZT=0$, this gives
\begin{equation}\label{eq:pencil}
             M(v)=Z(\dot U_1 U_1^{-1}T-\dot T).
\end{equation}
Here we keep each $h_i$ fixed in $\dot T$. The raw derivative of
the cross product along the fiber is a multiple of $h_i$. That multiple
can vary with $i$ and must be removed when using the fixed chart for
$U_1$. In contrast, in (A) row rescaling in the moving last block
does not change the projection to the fixed first block.
For seven lines one entry is nonzero
on a generator. For eight lines take a basis $v,w$ and form
$aM(v)+b'M(w)$. Four of its cubic minors have independent evaluations
at four arguments, as certified in the appendix. The minors therefore
span all binary cubics, so they have no common zero in $\PP^1_\CC$.

All elimination steps use rational operations with certified nonzero
denominators. A nonzero residue proves nonvanishing in characteristic
zero after clearing denominators. The maximal ranks fix the dimensions
of the kernels used in subsequent steps. The certificates thus prove
open conditions on an irreducible chart. Relabeling views and intersecting
the finitely many opens proves the final assertion.
\end{proof}

\subsection{Comparing branches}
\begin{prop}\label{prop:middle}
For $(n,m)=(7,5),(8,4)$ the stabilizer is diagonal and the general
ordered fiber consists of one projective class.
\end{prop}
\begin{proof}
Take $g=(\sigma_j)$ stabilizing $V_{n,m}$, including possibly the
identity. At a general image $h$ compare an arbitrary lift $(x,C)$
of $h$ with an arbitrary lift $(y,B)$ of $gh$, using $x,y$ for
normalized worlds. Lemmas~\ref{lem:generic} and \ref{lem:tests}
apply to both. In normalized charts the maps have full column rank
equal to the dimension of the smooth image, so the lifts are local
analytic inverse branches. Pull back the second conormal spaces by
the permutations, indicating them by primes. Since the projected conormal is intrinsic, we obtain
\[
             P=P_1=P'_1\subset I=N\cap N',\qquad N=N_1,\ N'=N'_1 .
\]
We may work where the intersection dimension is locally constant.
Indeed, in the algebraic relation between the two normalized lifts,
restrict each dominating component to its open locus of constant
generic rank. The omitted loci have lower-dimensional image by
generic finiteness. There are only finitely many components.

Vary $C_m$ alone. Then $N$ is constant, whereas $(y,B_1,\ldots,B_{m-1})$
varies on a fiber of dimension $d$. If $\dim I=c$, then $P=I$ is
determined by $N'$ with $N$ fixed. Constant-rank intersection is
analytic locally, so the variation of $P$ has rank at most $d$,
contrary to (A).

The only intermediate dimension $c<\dim I<b$ occurs for eight
lines with $\dim I=4$. Let $v'$ denote the induced tangent to the
shorter fiber. Extend each element of $I$ to a local section of the
intersection and differentiate. The section stays in the constant $N$,
so
\[
                 dN'(v')(I)\subset (N+N')/N'.
\]
The right side has dimension one and $I$ has codimension one in $N'$.
Hence $\rank dN'(v')\le2$. Test (B) forces $v'=0$ in every direction.
Then $N'$ is constant along the variation and $P$ stays in a fixed
four-plane. Its derivative images lie in the one-dimensional $I/P$,
contradicting (A).

Thus $N'=N$ locally. Test (B) again gives $v'=0$. Changing the moving
and observed views proves that $y$ is locally independent of every
camera when $x$ is fixed. Varying each camera freely and taking
Zariski closures gives
\[
                    \sigma_jD_x=D_y\qquad (1\le j\le m).
\]
Indeed a Euclidean open set of cameras is Zariski dense and both
varieties are irreducible of dimension 11. Triviality of the stabilizer
of $D_x$ gives equality of all $\sigma_j$. For $g=1$ the same argument
identifies the ordered worlds by Proposition~\ref{prop:world}, then
identifies their cameras. This proves both assertions.
\end{proof}
\section{Three views and nine lines}\label{sec:nine}
\subsection{Transfer and camera identification}
For a general triple of cameras $\cC$ write $X_{\cC}\subset H^3$
for the closure of the images of a single moving line. This is the
line multiview variety studied by Breiding et al.\
\cite[Thms.~2.1 and 2.5]{LMV}. Its determinantal ideal for general
cameras is described in \cite[Thm.~1.1]{Ideals}. By
Lemma~\ref{lem:two} it is an irreducible fourfold birational to
any two image factors. Use dual world coordinates and normalize
the camera transposes to
\begin{equation}\label{eq:trans}
 P x=(Ax,qx),\qquad Q y=(Dy,ry),\qquad R z=(z,0),
\end{equation}
where $q,r$ are nonzero rows. Eliminating the last coordinate between
the first two planes gives the transfer rule
\begin{equation}\label{eq:T}
 T(x,y)=(ry)Ax-(qx)Dy,\qquad T(x,y)\in\langle z\rangle .
\end{equation}
For general $x,y$ the third image is $[T(x,y)]$ and $X_{\cC}$
is the graph closure. Zero evaluation in \eqref{eq:T} requires care
when solving for cameras.

The line constraint and recovery of a projective camera triple with
linearly independent centers from its trifocal tensor are classical
\cite[Props.~13 and 15]{Kileel}. We start one step earlier, with the
graph closure alone. The slice ranks below recover the transfer tensor
up to scale from this graph and give a direct camera reconstruction.

\begin{lemma}\label{lem:transfer}
The variety $X_{\cC}$ determines a general camera triple up to
projectivity among general triples. Inequivalent such triples have
intersection of their varieties of dimension at most three. At the
true general cameras, a triple assembled from observations of more
than one true line does not belong to $X_{\cC}$ for general generators.
\end{lemma}
\begin{proof}
For nonzero $x$ the slice $T(x,\cdot)$ has rank one if $qx=0$
and rank at least two otherwise. Indeed $A|_{\ker q}$ and
$D|_{\ker r}$ are injective, and in the latter case one may restrict
to $\ker r$. The opposite slices give the analogous test for $r$.
No slice is identically zero. Thus a common factor of the three
coordinates cannot have bidegree $(1,0)$ or $(0,1)$, and bidegree
$(1,1)$ would force one-dimensional value span. Unique factorization
now shows that equal rational maps have proportional polynomial triples.
The slices recover $[q],[r]$. Aligning their scales, $T'=\lambda T$
implies
\[
      A'=\lambda A+wq,\qquad D'=\lambda D+wr
\]
by restricting first to the two kernels and then comparing at a
general pair. This is exactly the dual projectivity with block rows
$(\lambda I_3,w)$ and $(0,1)$ preserving $R$ up to scale.
The dimension bound follows by irreducibility. Finally a mixed
triple uses at most two views of each contributing line. Its entries
vary freely in six dimensions at fixed general cameras, by independent
variation of the lines and Lemma~\ref{lem:two}.
\end{proof}

\subsection{Counting the balanced fiber}
Aholt and Oeding \cite[Computation~6.1]{AO} report degree 297 for
the trifocal variety. A general linear section of complementary
dimension and the equations imposed by nine matched lines are different
intersection problems. Larsson et al.\ \cite[Sec.~7.1, footnote~4]{Larsson}
already pointed out the discrepancy with their count of 36 and the
role of degeneracies. We derive 36 below by classifying the zeros of
\eqref{eq:T} on a projective bundle. In particular, the numbers of
extraneous solutions refer to this specific system of equations.

\begin{prop}\label{prop:degree}
Nine ordered triples of general complex image lines have exactly
36 simple reconstructions modulo projectivity. Their camera classes
are distinct. For real data in this generic locus the number of real
reconstructions is even.
\end{prop}
\begin{proof}
We first compactify \eqref{eq:T}, then remove its extraneous solutions.
Over $B=\PP^2_q\times\PP^2_r$ the spaces of scalar bilinear forms
\[
 W_{q,r}=\{a(x)r(y)+q(x)d(y):a,d\text{ linear}\}
\]
form a rank-five subbundle of the trivial bundle of bilinear forms.
Let $E=W^{\oplus3}$ and $\pi:M=\PP_B(E)\to B$ parametrize lines in
the fibers. Thus $\dim M=18$ and points are $([q],[r],[T])$.
For chosen representatives $q,r$ the kernel of the presentation of
$T$ consists of $(wq,wr)$. Together with overall scale this gives
exactly the residual action in Lemma~\ref{lem:transfer}. On the ordinary
locus the representation therefore has no finite multiplicity.

General data preclude coincident centers of any pair. Moreover the
argument of Lemma~\ref{lem:generic} excludes from the fibers of general
ambient data any prescribed invariant proper closed locus of valid
generators, even before dominance is proved. Here its image dimension
is at most $69-1-15=53<54$. We can in particular assume that no true
line of any valid lift meets a baseline joining two centers. This makes
the planes of a pair distinct and the last coordinates $qx_i,ry_i$
nonzero. All valid lifts must therefore occur in our presentation.

\smallskip\noindent\emph{Exceptional tensors.}
Each of the nine constraints $T(x_i,y_i)\bmod\langle z_i\rangle=0$
is two sections of $\OO_M(1)$ for fixed data. We first exclude two
types of tensor that could give larger incidence fibers.
If $T=v g(x,y)$, then at least eight pairs annihilate $g$ since the
$z_i$ are distinct. Eight general pairs annihilate a unique bilinear
form up to scale and that form has rank three. To see the open condition,
use the six off-diagonal matrices $e_i e_j\tr$ and the two matrices
$(e_i+e_3)(e_i-e_3)\tr$ for $i=1,2$. They span the trace-zero
matrices. But every form in $W_{q,r}$ has rank at most two.
If $A|_{\ker q}=0$, then $T=q(x)D'y$. At least seven $qx_i$ are
nonzero. An invertible $D'$ would relate seven general pairs by a
homography. At rank two at least six of their $z_i$ would be collinear
since at most one $y_i$ is in the kernel. Rank one was excluded above.
Interchanging the factors excludes $D|_{\ker r}=0$.

For every remaining tensor the allowed data for one track have dimension
at most four. If $T\ne0$ at the pair, $z$ is determined. On the chart
$qx=ry=1$ the zero equations are affine linear in four variables.
If consistent, their linear part has rank equal to the dimension of
the value span, at least two, by translating a zero to the origin.
When $qx=0$ and $ry\ne0$ one needs $Ax=0$, leaving at most finitely
many $x$ on $\PP(\ker q)$, and likewise on the opposite chart.
When both vanish the pair has dimension two. Thus the zero pairs
always have dimension at most two even when $z$ is free to add two more.

Consequently a prescribed proper closed subset of $M$ contributes
dimension at most $17+9\cdot4=53$ after the preceding exclusions.
For general data we may assume at every solution that the two kernel
restrictions are injective with distinct two-dimensional images
spanning $\CC^3$. These conditions hold, for example, when
$q=r=e_3\tr$, $A=[e_1\ e_2\ 0]$, $D=[e_2\ e_3\ 0]$.
With just one last coordinate zero, $T$ is now nonzero and the data
dimension drops to three. With both nonzero and $T=0$ the affine
linear part has rank three, again giving at most three parameters
including $z$. A single drop suffices to miss general data.

\smallskip\noindent\emph{Two types of track.}
In an ordinary track $qx,ry,T(x,y)$ are nonzero. We may exclude
$Qy\in\im P$ and $Px\in\im Q$ as additional proper conditions on
the pair. This ensures that the intersection line avoids the first
two centers. It avoids the third since $qx\ne0$. In a base track
$qx=ry=0$ and $z$ is free. Generically $Ax,Dy,z$ are independent,
since the first two vary in distinct two-planes and $z$ is arbitrary.
Failure again costs a dimension. Such a track gives three independent
back-projection planes, so it has no spatial line.

At ordinary tracks, varying $z$ spans the two residual directions.
At base tracks vary $qx,ry$ through $x,y$ to get $-Dy,Ax$ modulo
$\langle z\rangle$, also independent. These variations are independent
across tracks. The total incidence on this open locus is smooth
of dimension $18+54-18=54$. By generic smoothness in characteristic
zero, dominant components have reduced zero-dimensional general fibers,
and the others miss general data. Projectivity gives a finite zero
scheme, possibly empty so far. In particular the actual sections can
be counted by their top intersection even though their coefficients
are constrained.

\smallskip\noindent\emph{Intersection and subtraction.}
At most two base tracks occur since no three of the general $x_i$
are collinear. Prescribe $j=0,1,2$ specific base tracks. This cuts
$B$ down to $B_j\simeq\PP^{2-j}\times\PP^{2-j}$. At each such track
the two original differential equations with fixed data are an
invertible combination of $d(qx_i),d(ry_i)$. Replacing the two
sections by the base conditions thus preserves simplicity.

Write $u,v$ for the hyperplane classes of the factors. The presentation
of $W$ gives
\[
0\longrightarrow\OO(-1,-1)\longrightarrow
 \OO(-1,0)^3\oplus\OO(0,-1)^3\longrightarrow W\longrightarrow0 .
\]
For $\xi=c_1(\OO_M(1))$ the projective bundle formula
$\pi_*(\xi^{14+a})=[1/c(E)]_a$ in the lines convention
\cite[Ch.~3]{Fulton} gives the number containing the prescribed tracks as
\[
 N_j=\int_{\pi^{-1} B_j}\xi^{18-2j}
 =[u^{2-j}v^{2-j}]\frac{(1-u-v)^3}{(1-u)^9(1-v)^9}.
\]
Simultaneously reversing both signs gives the same coefficients because
the extracted total degree $4-2j$ is even. Expansion gives
$(N_0,N_1,N_2)=(297,33,1)$. There are 36 points with exactly two
base tracks and $9\cdot33-2\cdot36=225$ with exactly one. Hence
\begin{equation}\label{eq:36}
                    297-9\cdot33+\binom92=36
\end{equation}
ordinary points remain. Lifting $T$ by a local linear splitting and
intersecting the planes gives an inverse in local coordinates.
Distinct points give distinct camera classes, and each class fixes
the reconstructed lines. This proves dominance and simplicity.

For real input in this open set, conjugation permutes the 36 points. At a fixed point
choose real representatives of $q,r,T$ and solve the real linear
system for $A,D$. The resulting intersections are real. Nonfixed
points occur in pairs, proving parity.
\end{proof}

For nine lines the first three images therefore have $36(9!)^2$
different unordered worlds, by the all-lifts argument of
Lemma~\ref{lem:extra}. For general real generators at least two occur
in the true ordering. A fourth view gives uniqueness by that lemma.

\section{A tenth line and the permutation group}\label{sec:ten}
\begin{prop}[Recognition of ten-line subsets]\label{prop:ten}
In three general complete views of $n\ge10$ lines, choose ten
observations in each view. A valid joint explanation of these subsets
exists exactly when the three selections come from the same ten world
lines. In that event the matching, cameras and selected lines are unique.
\end{prop}
\begin{proof}
First suppose $n=10$ and a proposed alignment contains one correct
triple. Put it last. The first nine true tracks give general data, so
all their realignments together have only finitely many candidate camera
classes. All satisfy the generic conditions of Lemma~\ref{lem:transfer}
by Lemma~\ref{lem:generic} and Proposition~\ref{prop:degree}. Holding the
first nine generators fixed, the last line moves densely in $X_{\cC}$
at the true cameras. Every inequivalent candidate imposes membership
in a subvariety of dimension at most three. Even if its rational
transfer is undefined, validity still implies membership in its graph
closure. These finitely many proper conditions are avoided. Equivalently
the bad incidence has dimension at most $69+3<69+4$ before normalizing
the true generators. At the true cameras no mixed triple is possible
and the lines are recovered by two-view intersection. This also proves
uniqueness for the correct ordering. In particular $\dim V_{10,3}=58$.

It remains to exclude a symmetry with no correct triple. Suppose the
stabilizer contained a nondiagonal element. Multiplication by a common
permutation gives $g=(1,a,b)$, with, say, $a(i)\ne i$. Choose
$j\notin\{i,a(i)\}$ and $s=(i\ j)$. The commutator with $(s,s,s)$ is
\[
           (1,asa^{-1}s^{-1},bsb^{-1}s^{-1}).
\]
It is nonidentity because $asa^{-1}$ moves $a(i)$ whereas $s$ does
not. The union of the supports lies in
$\{i,j,a(i),a(j),b(i),b(j)\}$. There is a common fixed index.
This element of the stabilizer would thus yield a generically realizable
incorrect alignment with a correct triple, already excluded. The
argument takes commutators in the stabilizer of the variety, where
closure under composition holds. Accidental alignments at a single
input need not form a group.

For larger $n$, suppose only $c\le9$ world lines are common to all
three selections. Their complete images are dominant in $H^{3c}$
by projecting the nine-line problem. Conditional on general cameras
and these $c$ lines, each other contributing line supplies at most two
images, which vary freely by Lemma~\ref{lem:two}. Thus the selected
data are dominant in $H^{30}$, of dimension 60. They avoid the finite
union of permuted copies of $V_{10,3}$ of dimension 58. When $c=10$
the first part applies. There are finitely many selections, so the
conclusion holds simultaneously.
\end{proof}

Every ten proposed tracks in a full realization must pass this test.
Consequently all triples are correct, the cameras are fixed by any ten
and the remaining lines follow by intersection.

\paragraph{Completion of the upper bounds.}
For any $n\ge6$ the threshold reconstruction fixes the world. Each extra
general image then has a unique assignment and camera by
Proposition~\ref{prop:world}. Alternatively, projecting a symmetry to
any threshold-sized set of views forces equality of its components
there. The shorter maps are dominant by Proposition~\ref{prop:six},
Lemma~\ref{lem:tests}, Proposition~\ref{prop:degree} and
Lemma~\ref{lem:two}, respectively, followed by forgetting views.
Their constructible images contain opens whose finitely many permuted
translates have nonempty intersection. This proves \eqref{eq:stab}
and the complex matching count in Theorem~\ref{th:main}. It also gives
\[
              \dim V_{n,m}=\min\{2nm,4n+11m-15\}.
\]
Real uniqueness follows by the descent argument of
Section~\ref{sec:ordered}. We next prove sharpness for world recovery.
\section{Shared images and sharp error correction}\label{sec:consensus}
\begin{lemma}[Two generic prefixes]\label{lem:two-worlds}
Put $k=k_n$. In each of two copies of the valid $k$-view source
prescribe any dense Zariski open set in advance. There are generators
in the respective opens, over $\CC$ or over $\RR$, with the same
ordered images and inequivalent unordered worlds.
\end{lemma}
\begin{proof}
For seven, eight and at least ten lines the normalized fiber at a
general point of the shorter problem has dimension respectively
$1,2,7$, by the ranks in Lemma~\ref{lem:tests} and the two-view
construction. Choose one generator in both opens. The differential
in the original parameters is surjective. Its kernel has dimension
15 plus the indicated dimension. With the world fixed, each camera
is uniquely determined locally by Proposition~\ref{prop:world}.
The set of lifts with the same unordered world is locally contained
in finitely many projective orbits, since one may try each renaming
and a general view has unique assignment. Hence the local fiber contains
another world in the prescribed open. Over $\RR$ the submersion theorem
applies before any normalization, with a real orbit of dimension 15.
This avoids an assumption that the fourth graph is diagonalizable
over $\RR$.

For nine lines take general ordered triples. The 36 classes are
inequivalent even as unordered worlds, by Proposition~\ref{prop:world}
on every lift. For real data choose a general real generator so parity
supplies another real class. For prescribed opens that are not invariant,
first saturate each by projective changes of coordinates. The resulting
opens are invariant, so Lemma~\ref{lem:generic} applies. A real orbit
meeting an open over $\CC$ also has a real representative in it, by
density of real projectivities.

For six lines take the two submersions of Proposition~\ref{prop:six}
on small neighborhoods where the worlds stay separated by the extra
camera. The set of pairs of lifts having equal images is locally a
smooth fiber product. Both projections are submersions since either
lift can follow any small image variation. The preimage of either
prescribed open is therefore dense and open there in the Euclidean
topology. Their intersection is nonempty, also over $\RR$.
\end{proof}

This proves the remaining lower bound of Theorem~\ref{th:main} at $k$
and at every smaller length by restricting to a common subsequence,
pulling back any prescribed opens before the construction. The table
then yields \eqref{eq:q} for all $n$. In particular
$(4n-15)/(2n-11)=2+7/(2n-11)$ lies strictly between two and three
for $n\ge10$.

\paragraph{From shared views to distance.}
A world can generate many different sequences because each camera
can move. Fix a general clean sequence of length $m\ge q_n$. Every
valid sequence from a different world has Hamming distance at least
$m-q_n+1$ from it, by applying Theorem~\ref{th:main} to all subsets
of $q_n$ indices. The classical distance criterion \cite{Hamming}
then suggests the bound $m-q_n+1\ge2t+1$. For sharpness we need
two possible clean sequences from different worlds in the prescribed
generic sets. Lemma~\ref{lem:two-worlds} supplies their shared part.
We use maximum consensus, a standard objective in robust geometric
estimation \cite{Li}, with exact agreement of a complete image as
the unit of consensus.

\begin{proof}[Proof of Theorem~\ref{th:errors}]
For a received sequence $(S_j)_{j=1}^m$, score a world $W$ by
\[
 s(W)=\#\{j:\ \text{some valid camera on }W
                   \text{ gives exactly the set }S_j\}.
\]
The quantifier ranges over the reconstruction field. Ill-formed sets
give no vote. Membership in a Zariski closure cannot replace the
existence test. To maximize the score, enumerate subsets of indices
and within-view bijections, impose incidence and the open rank and
distinctness conditions, and choose a feasible subset of maximum size.
The tests are polynomial feasibility problems, with real feasibility
required in the real model.

Impose Theorem~\ref{th:main} on every $q_n$-subset of the clean sequence
before the adversary acts. Write $A$ for its world and $e\le t$ for the
number replaced. No other world can explain more than $k=q_n-1$
unchanged views. Therefore
\begin{equation}\label{eq:score}
 s(A)\ge m-e,\qquad s(W)\le k+e\quad(W\ne A),\qquad
 s(A)-s(W)\ge m-k-2e .
\end{equation}
At \eqref{eq:errors} the last bound is positive. The assignments and
cameras of unchanged views now follow from Proposition~\ref{prop:world}.

For necessity let $M=k+2t$. Prescribe dense open conditions separately
on two \emph{full clean} sequences of length $M$, including uniqueness
on every $q_n$-subset whenever possible. Forget their last $2t$ cameras.
The projection of each open contains a dense open in the prefix source.
For prefixes there the allowed extensions are nonempty open subsets of
the product of camera spaces, so real prefixes admit real extensions
by density. Use Lemma~\ref{lem:two-worlds} with these two prefix opens.
We obtain worlds $A,B$ sharing the same $k$ images $H$ and extend
each with its own $2t$ cameras. Form the received word by the rule
\[
\begin{array}{c|ccc}
 \text{indices} &1,\ldots,k & k+1,\ldots,k+t & k+t+1,\ldots,M\\ \hline
 \text{clean for } A&H&U_A&V_A\\
 \text{clean for } B&H&U_B&V_B\\ \hline
 \text{received}&H&U_A&V_B
\end{array}
\]
Each additional image of one sequence is impossible for the other
world, since otherwise it and $H$ would contradict uniqueness on
$q_n$ views of the first sequence. Both worlds score $k+t$. A third
world can take at most $k$ votes from $(H,U_A)$ and at most $t$ more.
Thus both interpretations maximize consensus, and any rule applied
to this one received word must fail for at least one clean sequence.

For every smaller positive $m$ restrict the two clean words and the
received word to the same $m$ indices. This cannot increase either
replacement count. Any desired generic conditions on the shorter clean
words can be imposed by pullback to length $M$ at the outset. This
proves sharpness for arbitrary decoders, including $t=0$.
\end{proof}

For example, six lines and eleven received images with one replacement
can produce a ten-to-ten tie. Twelve images guarantee a score of at
least eleven against at most ten. Even above the threshold an adversary
can substitute another view of the true world. In general neither the
changed indices nor their original cameras or images can be inferred.
\section{Individual line replacements and mixed errors}\label{sec:line-errors}

Whole-image consensus gives a damaged image no credit for the lines
it retains. To use those lines we compare the assignments in two
explanations of the same received data. We first allow only individual
line replacements.

\paragraph{Assignments and budgets.}
Let $n\ge9$ and let $b\ge1$ be an integer. Each received image is a
multiset of $n$ image lines. Temporarily number its occurrences, including
separate numbers for equal entries. An explanation consists of a world,
a valid clean camera sequence and, in each image, a bijection from the
world labels to the occurrences. A label incurs an error if the value
assigned to it differs from its clean projection. Each label incurs
at most $b$ errors across the sequence and each view at most $c$
errors, where $1\le c\le n$ is an integer. The charge belongs to
the spatial line whose projection was replaced, even if the inserted
value copies another projection. All choices may depend on the entire
clean sequence. Each explanation chooses its own bijections and error
locations. At $c=n$ an adversary may replace all projections in a
view, spending one unit of every line's budget.

\paragraph{Which entries are corrupted?}
In an array with lines as rows and views as columns, $b$ and $c$
bound the number of errors in each row and column. Such bounds
appear in robust principal component analysis \cite{AltProj}.
Hand, Lee and Voroninski \cite{HLVSfM} allow arbitrary corruptions
with degree bounds on both sides of a camera--point graph. They
recover locations and structure with known orientations under
probabilistic assumptions on the geometry and graph. In our setting
the row index of a received occurrence is itself a choice made by
each explanation. Even with the same world and cameras, two
assignments can charge different labels for the same occurrence.

\begin{theorem}[World recovery under line substitutions]\label{th:line-errors}
For $n\ge9$, $b\ge1$ and every $1\le c\le n$, the sharp generic
condition for unique recovery of the unordered world over either
field is
\begin{equation}\label{eq:line-threshold}
                         m\ge (n+1)b+2 .
\end{equation}
At $m_0=(n+1)b+1$ there are at most two worlds. If two occur, they
agree on $n-1$ lines after alignment and all explanations agree on
the cameras. This ambiguity is attainable with $c=1$ and both
generators in separately prescribed dense open sets.
\end{theorem}

We prove sufficiency for $c=n$ and necessity for $c=1$. The
conditional statement at $m_0$ leaves open the camera ambiguity
when the world is unique. Theorem~\ref{th:cameras} quantifies it.

\paragraph{The cost of losing the labels.}
For comparison, supply both the cameras and the labels of every
received entry, keeping the same budgets. Then $2b+2$ views are
necessary and sufficient. Two explanations agree on at least $m-2b$
entries of each row. Two correct projections determine the line
by Lemma~\ref{lem:two}. Conversely, at $2b+1$ views move one line
in its first back-projection plane, preserving validity by a small
perturbation. In the remaining views receive its old projection
$b$ times and its new projection $b$ times. Each explanation
charges only that row. With unknown assignments the lower bound
in Theorem~\ref{th:line-errors} still uses identical cameras on
both sides. Thus even supplying the cameras leaves a gap of
$(n-1)b$ views between the labeled and unlabeled thresholds.

\subsection{How much can two explanations share?}
Call the true world $A$ and the competing world $B$. Generality is
imposed only on $A$ and its clean cameras. For the equality case we
record two open conditions on this generator. For each line of $A$,
its back-projection planes in any two views are distinct, and no four
camera centers are coplanar. Each condition is nonempty since we can
choose the centers freely, in particular in distinct planes through
a given line. For fixed $n,m$ we intersect these finitely many dense
opens before any errors are chosen.

In view $j$, strike out every received occurrence charged by at
least one explanation. Write $d_j$ for the number struck out,
$0\le d_j\le n$. The survivors give a partial bijection of size
$n-d_j$ from labels of $B$ to labels of $A$ whose projections
agree. Call it the \emph{common matching}. Distinguishing occurrences
makes this well defined even with repeated values. The decoder
need not know the matchings.

For $m\ge m_0$ we have, with $x_+=\max(x,0)$,
\begin{equation}\label{eq:survivors}
 \sum_j d_j\le2nb,\qquad
 E=\sum_j(2-d_j)_+\ge\sum_j(2-d_j)\ge2m-2nb\ge2b+2 .
\end{equation}
Each view with $d_j>2$ contributes negatively to the signed sum.
Retaining this distinction will be essential at $b=1$.

A partial bijection from $B$ to $A$ is \emph{realized by a projectivity}
if one projectivity takes each indicated spatial line to its partner.
We allow such bijections independently of the images. Two elementary
facts will let us pass from agreement of projections to agreement
of lines.

\begin{lemma}[Agreement on five and six lines]\label{lem:overlap}
Let $A$ be general. A projectivity taking an ordered quintuple of
distinct lines of $A$ to another such quintuple preserves the five
indices individually and is the identity. Hence two partial bijections
realized by projectivities and sharing at least five domain labels
of $B$ agree on their overlap and are realized by the same projectivity.

Let $T$ be an ordered sextuple in $A$ and $U$ any ordered sextuple
admitting a valid view. If $T,U$ are not projectively equivalent in
the given order, the set of valid cameras on $T$ whose ordered images
are also obtainable from $U$ has dimension at most ten.
\end{lemma}
\begin{proof}
With the determinants of \eqref{eq:matching}, the ratio
\[
        \rho_{ijkl}=\frac{g_{ij}g_{kl}}{g_{ik}g_{jl}}
\]
is independent of bases and invariant under world projectivities.
Two ordered fours with different underlying index sets have different
ratios generically. Vary a line exclusive to one set. In its ratio
the two factors involving that line pair it with different partners.
One can meet either partner and miss the other, so the ratio varies,
whereas the second ratio stays fixed. There are finitely many choices.
A projectivity of the stated quintuples therefore preserves each
four-element subset under the indicated matching. Intersecting these
subsets recovers each index. Triviality of the pointwise stabilizer
follows from the graph argument in Proposition~\ref{prop:world}.
Applying this conclusion to the composition of one projectivity with
the inverse of the other proves the overlap assertion.

For the second assertion it is essential to allow special $U$.
The irreducible $D_U$ has dimension at most 11, so containment
$D_T\subseteq D_U$ would give equality. We show that equality forces
ordered equivalence. By Proposition~\ref{prop:six} and
Lemma~\ref{lem:generic}, there is a dense open $O\subset Y_6^9$ over
which every valid lift satisfies the world conditions of
Proposition~\ref{prop:world}. Write $\mathcal P_T$ for the open set
of valid cameras on $T$ and $\phi_T(C)=f_{6,1}(T,C)$. For general $T$,
\[
 O_T=\{\mathbf C\in\mathcal P_T^9:f_{6,9}(T,\mathbf C)\in O\}
\]
is dense open. Indeed, dominance makes the inverse image of $O$ dense
open in the source. Its projection contains a dense open set of
sextuples $T$. For each such $T$, the set $O_T$ is nonempty and
open in the irreducible product $\mathcal P_T^9$.

Fix such a $T$. For any $U$ with $D_U=D_T$, the constructible set
of valid images of $U$ contains a dense open $V_U\subset D_T$.
Dominance of $\phi_T$ gives
\[
              O_T\cap\bigl(\phi_T^{-1}(V_U)\bigr)^9\ne\varnothing .
\]
The nine cameras may depend on $U$. Their images admit a valid lift
with world $U$ and belong jointly to $O$. Thus $U$ too satisfies the
required conditions, and Proposition~\ref{prop:world} gives ordered
equivalence. For inequivalent sextuples, $D_T\cap D_U$ is
therefore proper in $D_T$. Its inverse image under the valid camera
map on $T$ is proper in the irreducible eleven-dimensional camera
space, as claimed.
\end{proof}

Two consequences will be used repeatedly. First, if a matching of
at least six labels is not realized by a projectivity, it has a
six-label restriction with the same defect. Otherwise fix five labels
and add each other one in turn. The resulting projectivities agree
by Lemma~\ref{lem:overlap}. Second, given the general world $A$,
any six observations in a general clean view determine their source
labels and camera. Indeed the finitely many other ordered sextuples
in $A$ are inequivalent by the five-line assertion and hence excluded
by the dimension bound. For the correct sextuple the camera is unique
by Proposition~\ref{prop:world}.

\paragraph{Five observations.}
For any five specified lines of a general world, the camera map to
five ordered image lines is dominant with general fiber open in a
projective line. Indeed, add a sixth general line. At a general
world and camera the incidence matrix of Proposition~\ref{prop:world}
has rank 11. Its unique row dependence has a nonzero coefficient
pair in every two-row block. At least one pair is nonzero, and by
symmetry of the labels each such open condition holds generically.
Deleting any block thus leaves ten independent rows. Validity is
open in the resulting projective kernel, so the general fiber has
dimension one and the image has dimension ten. This also applies
when the five target observations come from a different choice
of five lines in $A$, since those targets are general.

\subsection{Bounding the family of competing worlds}
Call a partial bijection realized by a projectivity an
\emph{alignment}. Fix the combinatorial choices of common matchings.
For an upper bound on dimension we can ignore the discarded entries.
We work over $\CC$ and impose generality before the adversary acts.

\paragraph{The cost of an additional view.}
For fixed $A,B$, suppose a common matching has at least six pairs
and is not an alignment. By Lemma~\ref{lem:overlap} and its first
consequence, the true cameras admitting this matching have dimension
at most ten. Existence of a valid competing camera is a constructible
condition obtained by projecting the incidence of camera pairs.
For $r$ such views the product of the admissible sets has dimension
at most $10r$. Thus if a family of worlds in fixed coordinates has
dimension at most $q$, the admissible true camera tuples have
dimension at most $q+10r$. This excludes a general tuple when $r>q$.

\paragraph{Starting with partial views.}
Select $s$ views and retain only the common matches. Suppose two
selected views have at least five competitor labels in common. The
corresponding competitor centers must be distinct. Otherwise a
plane homography would relate the two ordered quintuples of true
observations. By Lemma~\ref{lem:two} they are jointly general for
any fixed choices of entries in the two views, whereas a homography
orbit has dimension at most eight in a space of dimension ten.

Let $Z$ be the closure of the true partial image as the true world
and the $s$ cameras vary, and put $R=\dim Z$. Fix these generators
at a general point, giving $y\in Z$. Order the retained competitor
outputs by the prescribed matchings. Its observation map $f'$ then
has the same target, even if the missing labels differ. Its source
has dimension $4n+11s$. Only components of $(f')^{-1}(Z)$ dominating
$Z$ can contribute over general $y$. On each such component the
fiber dimension theorem gives the bound
\[
        F_y=(f')^{-1}(y),\qquad \dim F_y\le4n+11s-R
\]
when the fiber is nonempty. No equality of image closures is needed.

Let $\mathcal P$ be the space of rank-three cameras up to scale.
For $r$ further views with at least six pairs each, consider the
constructible incidence $\mathcal I_y\subset F_y\times\mathcal P^r$.
A pair consists of a competitor lift and $r$ true cameras for which
the indicated matches are possible on that lift and none of the
$r$ matchings is an alignment. The fibers over $F_y$ have dimension
at most $10r$. Project instead by $\pi$ to the true cameras. Each
nonempty fiber contains the full projective orbit of a competing
lift, since a coordinate change transforms its $s$ cameras and all
witnessing cameras together. The orbit is free by the distinct
centers and Lemma~\ref{lem:two}. Hence
\begin{equation}\label{eq:camera-cost}
 \dim\pi(\mathcal I_y)\le\dim F_y+10r-15
             \le (4n+11s-15-R)+10r .
\end{equation}
Thus $r>4n+11s-15-R$ rules out these matchings. Unused views may
vary freely. A dimension drop over general choices of the generators
fixed first gives a proper exceptional closure in the full source
by the fiber dimension theorem. View choices, assignments, discarded
positions and alignment patterns are finite in number for fixed $n,m$.
We exclude their exceptional closures simultaneously.

\paragraph{Three views.}
Order the views so that $d_1\le\cdots\le d_m$. Whenever
$D=d_1+d_2+d_3\le3$, take $s=3$. Any two of these views have at
least $n-3$ competitor labels in common. Choose nine true labels
including every label omitted in the three views. By
Proposition~\ref{prop:degree} their ordered map is dominant.
Forgetting the specified entries leaves dimension $54-2D$, even
if one label is absent throughout. With these nine lines and the
cameras fixed, the first two projections of each additional line
vary freely by Lemma~\ref{lem:two}. Therefore
\begin{equation}\label{eq:three-rank}
 R\ge54-2D+4(n-9),\qquad 4n+33-15-R\le2D .
\end{equation}
In particular $r>2D$ suffices in \eqref{eq:camera-cost}.

\begin{lemma}[Agreement on all but one line]\label{lem:partial-three}
For $m\ge m_0$ every valid competitor shares at least $n-1$ spatial
lines with $A$ after a projectivity and renaming.
\end{lemma}
\begin{proof}
It suffices to prove this for $m=m_0$. Restricting to that many
views preserves feasibility and both worlds. Write $g$ for the
number of views with $d_j\le2$.

\smallskip\noindent\emph{Aligning $n-2$ lines.}
First suppose $b\ge2$. By \eqref{eq:survivors}, $E\ge6$, so at least
three views have $d_j\le1$. In particular $D\le3$. Charging the
remaining $m_0-g$ views with $d_j\ge3$ at their minimum cost gives
\[
 D+3(m_0-g)\le2nb,\qquad
 3g\ge(n+3)b+3+D\ge27+D .
\]
It follows that $g-3>2D$. Indeed $g\ge9$ for $D\le2$ and $g\ge10$
for $D=3$. Without an alignment of $n-2$ lines, the $g-3$ further
matchings of size at least $n-2$ would all fail to be alignments,
contradicting \eqref{eq:camera-cost} and \eqref{eq:three-rank}.
For $b=1$ the same conclusion follows from
Appendix~\ref{app:one-charge}. There the smaller surplus $E\ge4$
requires first aligning $n-3$ lines.

\smallskip\noindent\emph{The remaining two lines.}
Suppose the largest alignment has size $n-2$ and use it to identify
the fixed lines. In every view with $d_j\le1$, at least $n-3\ge6$
fixed competitor labels occur in the matching. Their six true
observations determine the labels and camera by
Lemma~\ref{lem:overlap} and its consequences. Thus the competitor
uses the true camera in those views. The two remaining competitor
lines together occur at least $E$ times in these
matchings, since each such view includes at least $2-d_j$ of them.

Each such line can occur in at most two of these views. Indeed, its occurrence in
three views would give three true back-projection planes containing
it. Two planes from the same true label intersect in that true line,
which would duplicate a fixed line or enlarge the alignment. For
two different labels the intersection is distinct from every true
line, since the true lines are pairwise skew. At most one plane
contains both this intersection and the third specified true line.
An independent general third center avoids that plane. These open
conditions apply to all the finitely many choices of triples.

Consequently $2b+2\le E\le4$. This leaves only $b=1$ and $E=4$.
Equality with the signed sum in \eqref{eq:survivors} forces every
$d_j\le2$. Each remaining line occurs twice among the views with
$d_j\le1$, so those views determine both lines by plane intersection.
There are at most four such views, leaving at least $n-2$ with
$d_j=2$. Fix the first set of views and its finitely many candidate
worlds. In the remaining views any matching that fails to be an
alignment is excluded by the ten-dimensional camera bound.

Two alignments of size $n-2$ share at least $n-4\ge5$ domain labels,
so they combine by Lemma~\ref{lem:overlap}. Maximality therefore
makes the alignment unique. In every $d_j=2$ view, charges on each
side are confined to its two complementary labels. Their combined
budget is four, yet each such view uses at least two charges. This
contradicts the presence of at least $n-2$ such views.
\end{proof}

\subsection{The last line and the equality case}
\begin{proof}[Proof of Theorem~\ref{th:line-errors}]
Suppose a different world explains the received sequence. Align
$n-1$ lines by Lemma~\ref{lem:partial-three}. Write $A_i$ and $X$
for the two different lines and call all others fixed. For real
inputs the alignment is real by uniqueness on five lines and
conjugation. Thus the complex dimension bounds also apply over
$\RR$.

Give each error on the differing line weight one and each error
on a fixed line weight $1/2$, summing over both explanations.
If $d_j\ge3$, the weight in this view is at least $d_j/2>1$
regardless of the cameras. If $d_j\le2$, the matching contains
at least $n-3\ge6$ fixed competitor labels, so the camera is the
true one. In such a view let $F$ denote the fixed projections,
$f_k$ the projection of fixed label $k$, and $a,x$ the projections
of $A_i,X$. Both $a,x$ lie outside $F$ by validity. At most one
such view has $a=x$, since two distinct back-projection planes of
$A_i$ intersect exactly in $A_i$.

When $a\ne x$, errors on both sides cost at least one in total.
If one side is clean, the other must charge its differing line,
whose projection is absent from the received image. Thus all
but at most one view cost at least one. The total weight satisfies
\begin{equation}\label{eq:weighted-errors}
          m-1\le W\le 2b+\tfrac12\,2(n-1)b=(n+1)b .
\end{equation}
This excludes every different world under \eqref{eq:line-threshold}.

\smallskip\noindent\emph{Two worlds at equality.}
At $m=m_0$ both inequalities in \eqref{eq:weighted-errors} are
equalities if another world exists. No view can have $d_j\ge3$,
so the two camera sequences agree. Every label exhausts its budget
in both explanations. Exactly one view has $a=x$ and is clean on
both sides. All other views cost exactly one. In particular when
one side is clean the charge on the differing line uses the entire
weight of that view. The possibilities are as follows.
\begin{center}
\begin{tabular}{@{}cllc@{}}
\toprule
Views & Charge in $A$ & Charge in $B$ & Received image\\
\midrule
$1$ & none & none & $F\cup\{a\}$, $a=x$\\
$b$ & $i$ & none & $F\cup\{x\}$\\
$b$ & none & $i$ & $F\cup\{a\}$\\
$b$ per $k\ne i$ & $k$ & $k$ & $(F\setminus\{f_k\})\cup\{a,x\}$\\
\bottomrule
\end{tabular}
\end{center}
Indeed, if both explanations err, equality forces both to charge fixed
labels. Charging different labels would require the received image to
contain all $n+1$ distinct members of $F\cup\{a,x\}$. Thus they charge
the same $k$, but assign different occurrences to it. The surviving
projections already fill all $n$ slots. Thus a word admitting two
worlds at this length has no repeated entry within a view.

Fix the true generator and the word. The $nb$ views differing from
the true images are determined by these data. Each contains just one
new value, the projection of $X$. Their back-projection planes all
contain $X$ and cannot all be identical, since $nb\ge9$ and our choice
of centers precludes four in one plane. Two distinct planes determine
$X$ uniquely. The view with $a=x$ rules out replacing a different
label by this same $X$, since $X$ and $A_i$ would then coexist with
identical projections in that view. Hence there is at most one
alternative unordered world.

It remains to exclude a further camera sequence on $A$ itself
when the second world exists. With the original cameras, each of
the $nb$ changed views needs at least one charge. Changing a camera
allows at most five common correct occurrences with the original
explanation, by six-line identification. Since that explanation
charges at most one label per view, a new camera costs at least
$n-6$ charges in a changed view and $n-5$ in an intact one.
Either change raises the minimum total above $nb$. Every explanation
on the other world has already been compared with the original one
by the equality argument. This proves agreement of all cameras.

\smallskip\noindent\emph{Attainment over both fields.}
Prescribe a dense open set of clean generators for each side at
length $(n+1)b+1$. Choose the true generator in their intersection,
also imposing the preceding generic conditions. In the back-projection
plane of $A_i$ in the first view, choose a different line $X$ close
to $A_i$. Lines in that plane form a projective plane. We can avoid
the center and preserve validity and the prescribed opens with all
cameras unchanged. The same choice is possible in a real neighborhood.
The first projections agree and all later projections differ by
two-view intersection. The worlds are inequivalent even after renaming,
since a projectivity sending the second world to the first would
send five fixed lines into $A$ and hence be the identity by
Lemma~\ref{lem:overlap}.

Use the first row of the table in view one and partition the remaining
views according to the other rows. Each explanation makes at most one
substitution per view and exactly $b$ per label. Thus the same received
word has two admissible origins. Restricting both clean sequences and
the word to the same shorter index set preserves feasibility. Pulling
back any prescribed opens for that shorter length before making the
construction proves sharpness at every smaller length.
\end{proof}

\subsection{How many cameras can change?}

Fix a general true generator and compare it with an explanation
on the same unordered world. By Lemma~\ref{lem:overlap} there is
a unique alignment of the two worlds. We compare
cameras after that alignment, up to individual scales.

For two multisets $U,V$ of size $n$, the substitution distance is
$n-|U\cap V|$, counting multiplicities \cite[Thms.~1--2]{KTMulti}.
Indeed one can retain precisely their multiset intersection. The
finite-alphabet comparison applies on the finite union of the
supports involved. On a fixed general world, the minimum distance
from the image of a general camera to that of any other valid camera
is $n-5$. Six shared projections force equality, while the construction
below keeps five. The usual
twice-the-error-budget test accounts for the first case of
\eqref{eq:camera-distance}. Attainment in multiple views also
requires distributing the charges across spatial labels.

\begin{theorem}[Camera disagreement on a fixed world]\label{th:cameras}
Let $n\ge9$, $b\ge1$, $1\le c\le n$ and $m\ge1$. Under line
substitutions alone, the maximum number of cameras that can differ
from the true cameras in a single competing explanation on the same
world is
\begin{equation}\label{eq:camera-distance}
 H_c(n,b,m)=
 \begin{cases}
 0 & 2c<n-5,\\
 \min\{m,\lfloor 2nb/(n-5)\rfloor\} & 2c\ge n-5 .
 \end{cases}
\end{equation}
The maximum ranges over admissible received sequences and competitors.
It is attained on any prescribed set of that many indices over either
field.
\end{theorem}
\begin{proof}
Put $k=n-5$. Six common correct occurrences force the true camera by
the second consequence of Lemma~\ref{lem:overlap}. Thus every differing view
has $d_j\ge k$ and consumes at least $k$ charges across the two
explanations. This requires $2c\ge k$, and $h$ differences require
$hk\le2nb$.

Suppose $2c\ge k$. Number the $h=H_c(n,b,m)$ prescribed views
from $0$ to $h-1$ and identify the labels with $\mathbb Z/n\mathbb Z$.
Set $p_j=\lceil jk/2\rceil$ for $j\ge0$. Reduce the integers in
each of the following half-open intervals modulo $n$ to obtain
two label sets in view $j$.
\[
 S_j=[p_j,p_{j+1}),\qquad T_j=[p_{j+1},p_j+k).
\]
They are disjoint, cover $k$ labels and each have size at most
$\lceil k/2\rceil\le c$. Before reduction the $S_j$ concatenate
to one interval. So do the $T_j$, since $p_{j+2}=p_j+k$. Their
respective total lengths are $\lceil hk/2\rceil$ and
$\lfloor hk/2\rfloor$, both at most $nb$. Each label therefore
appears at most $b$ times on each side.

For each prescribed view keep the images of the five lines outside
$S_j\cup T_j$ fixed. If $u_i,v_i$ span such a line and $\ell_i$ is
its image under the true camera $C_j$, the equations
\[
             \ell_i\tr P_j u_i=\ell_i\tr P_j v_i=0
\]
give ten homogeneous linear constraints on twelve entries. The
solution space contains a projective line through $C_j$. Choose
a different valid $P_j$ nearby. None of its other projections belongs
to the true image set, since by validity that would yield a sixth
common observation and force $P_j=C_j$.

Receive the projection under $P_j$ on labels in $S_j$ and under
$C_j$ everywhere else, then forget the order. Using these assignments
the true explanation charges precisely $S_j$ and the competitor
precisely $T_j$. Keep all other views identical and clean. The
construction works in real neighborhoods as well, and sufficiently
small choices preserve any prescribed generic conditions holding
at the starting generator.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrc@{\qquad}rrr@{}}
\toprule
$n$ & $b$ & Views for the world & $c=1$ & $c=2$ & $c=n$\\
\midrule
9 & 1 & 12 & 0 & 4 & 4\\
9 & 2 & 22 & 0 & 9 & 9\\
9 & 3 & 32 & 0 & 13 & 13\\
10 & 2 & 24 & 0 & 0 & 8\\
20 & 3 & 65 & 0 & 0 & 8\\
\bottomrule
\end{tabular}
\caption{Maximum numbers of differing cameras at the threshold for
world recovery under three per-view limits.}\label{tab:camera-distance}
\end{table}

For $c=2$, Table~\ref{tab:camera-distance} shows the transition
between nine and ten lines. At $n=9,b=2$, take $p_j=2j$. Nine
views use four consecutive labels each, split into pairs. Each
side charges every label twice. The other thirteen views can be
clean. Adding any number of clean views preserves the disagreement.
More generally, for $2c\ge n-5$ there is no finite view threshold
for recovery of \emph{all} cameras. For $2c<n-5$ the world threshold
also guarantees all cameras and hence the clean projections with
their correspondence.

\subsection{Combining the two error budgets}
Now an explanation may designate at most $t$ indices as whole-image
replacements. No agreement is required there and those indices are
exempt from both substitution limits. On every other index the preceding
multiset and assignment rules apply. The designated indices can differ
between explanations.

For world recovery only pairs of explanations with different
worlds need to be separated. This objective has a parallel in
function-correcting codes \cite[Def.~1]{FCC}, where protection
depends on the value of a prescribed function of the message.
Here the geometric ambiguity at the line threshold supplies the
two worlds needed for sharpness. The additional $2t$ views follow
by the usual comparison of two error sets.

\begin{cor}[Mixed errors]\label{cor:mixed}
For $n\ge9$, $1\le c\le n$ and nonnegative integers $b,t$, the
least number of views guaranteeing generic world recovery over
either field is
\[
 M_n(b,t)=
 \begin{cases}
 q_n+2t & b=0,\\
 (n+1)b+2+2t & b\ge1 .
 \end{cases}
\]
\end{cor}
\begin{proof}
For $b=0$ apply Theorem~\ref{th:errors}. For $b\ge1$, discard the
union of the two proposed sets of whole-image replacements. At least
$m-2t$ indices remain. Both explanations satisfy the line budgets
on this common subsequence. Impose Theorem~\ref{th:line-errors} in
advance on every possible remaining subsequence of sufficient length.
The worlds agree if $m-2t\ge(n+1)b+2$.

Conversely, take the ambiguous word of length $(n+1)b+1$ constructed
above. Extend each underlying clean generator by $2t$ general cameras.
As in Section~\ref{sec:consensus}, first project any prescribed dense
opens for the full sequences to the prefix spaces and choose the two
prefixes in the resulting opens. Then each extension is available on
a nonempty open of the camera product, also over $\RR$ for real
prefixes. Append the first $t$ new images of $A$ and the last $t$
new images of $B$ to the received word. Each explanation designates
the other side's contribution as whole-image replacements and retains
its original line charges on the prefix. Restriction to common indices
again yields all shorter lengths.
\end{proof}

For $n=9$ and $b=1$, the equality table gives eleven images, with
one clean on both sides, two clean on just one side and eight damaged
on both sides. A twelfth view guarantees recovery under the line
budgets. Allowing one additional whole-image replacement raises the
guarantee to fourteen. 

\paragraph{A finite decoding procedure.}
At the mixed threshold with $b\ge1$, at least
$m-t-nb\ge b+2+t\ge3$ views are completely clean. Try every choice
of $t$ whole-image indices to set aside, padding the actual set if
necessary. In the correct choice at least $m-2t-nb\ge3$ intact
views remain. Try every triple of remaining views and every alignment.
For nine tracks enumerate the isolated ordinary solutions in the
normalized projective bundle of Section~\ref{sec:nine}, where the
world projectivity and camera scales have been removed. Lift each
additional track by intersecting two back-projection planes and
checking the third projection. Retain only valid lifts, and over
$\RR$ require real worlds and cameras throughout. Degenerate trials
can be skipped whenever the required isolated solution or intersection
is absent. Some clean trial contains the true solution by
Proposition~\ref{prop:degree}.

A damaged view may contain fewer than six genuine projections.
To test a candidate world, enumerate in each remaining view all
bijections to the received occurrences and all sets $S$ of at most
$c$ labels on which errors are allowed. For the labels outside $S$
impose the homogeneous linear incidence equations for the assigned
image lines. Test whether the solution space contains a valid camera.
In coordinates on this linear space, rank three, rank two on each
line and pairwise distinct images are open conditions. For each,
check that at least one defining minor or cross-product component
for nonvanishing is a nonzero polynomial. The product of the chosen
polynomials is nonzero, so all conditions can be met simultaneously
over either infinite field. A witness can be found by evaluating
on a grid with more points per coordinate than the product's degree.
Record each feasible $S$ with a camera and bijection. An accidental
match inside $S$ only reduces the actual cost.

Use dynamic programming with initial state $0$ in
$\{0,\ldots,b\}^n$. In each view add the indicator vector of
one recorded $S$ and discard states outside the box. Store a
predecessor and witnesses for each reachable state. A surviving
final state gives a joint explanation since cameras can be chosen
independently. At indices set aside we may reuse any valid camera
on the candidate world. Conversely a feasible explanation supplies
its actual error sets, so the true trial survives. When $c=1$ the
same selection is a capacitated bipartite matching, with one option
per label and a further option for no error.

Every successful trial gives the true world by
Corollary~\ref{cor:mixed}. The recovered cameras are witnesses and
may differ from the originals. The procedure is finite for algebraic
inputs with exact arithmetic, or in a model providing exact polynomial
solving and equality tests. It can require factorial enumeration.

\section{Real matchings below the threshold}\label{sec:real}
The parity argument for nine lines concerns one ordering at a time.
A different construction shows that all orderings can be possible
simultaneously.
\begin{prop}\label{prop:real}
For $n=9$ and $n=8$ there is a nonempty Euclidean open set of real
three-view inputs admitting all $(n!)^2$ matchings. For nine lines
each matching there has at least two real worlds.
\end{prop}
\begin{proof}
Temporarily allow $x_1=\cdots=x_4=e_3$ in the first image. Write
$x=(s,t)$ with $s$ a two-vector and seek
\[
 Px=(Ls,t+us),\qquad Qy=(By,vy),\qquad Rz=(z,0),
 \qquad Px_i=\alpha_i Qy_i+\beta_i Rz_i .
\]
Here $L$ is $3\times2$, $B$ is $3\times3$, $u,v$ are rows and
$B_{11}=L_{11}=1$. First solve $By_i\sim z_i$ on the four repeated
positions, using two projective frames. For the remaining five solve
$(By_i\times z_i)\tr Ls_i=0$ for the five free entries of $L$.
The first three coordinates now determine $\alpha_i,\beta_i$ there.
Solve the five last-coordinate equations
\[
        [s_i\tr\ \ -\alpha_i y_i\tr]\binom{u\tr}{v\tr}=-t_i
\]
where the unknown is the stacked column of $u\tr$ and $v\tr$.
The first four coefficients follow from $\alpha_i=1/(vy_i)$ and
the first three coordinates. All operations are rational on open charts.

For an explicit regular point take $L=[e_1\ e_2]$, $u=0$, $B=I_3$,
$v=(1,0,1)$. At the first four positions set
$y=z=(j,k,1)\tr$ for $(j,k)\in\{0,-2\}\times\{0,1\}$ in that order,
with $(\alpha,\beta)=(1+j,-1-j)$. For the remaining positions,
indexed here by $i=1,\ldots,5$, take
\[
 \begin{aligned}
 x&=(1,i,i^2(i+1))\tr,& y&=(i,i^2-i^3,1)\tr,\\
 z&=(1,i,0)\tr-i^2y,&(\alpha,\beta)&=(i^2,1).
 \end{aligned}
\]
Direct substitution gives the equations. The third entry of $Qy$
is one, $Px$ has fourth entry different from the sum of its first
and third entries, and this fourth entry is nonzero. Thus the
intersection avoids all centers. In the order above the three
linear systems have determinants $16,-288,4032$. The full Jacobian
of the 36 scalar equations in the 18 free camera entries and the
18 coefficients has determinant $-18\,579\,456$ with the conventions
in Appendix~\ref{app:cert}.

Consequently on a nonempty Zariski open of the product with the first
four $x_i$ fixed, the rational construction gives a regular lift,
allowing precisely that repetition. The product is irreducible, has
dense real points and is invariant under all independent permutations
of $y$ and $z$. Intersect the inverse translates of the open and take
one real point there. For each ordering the real implicit function
theorem permits unrestricted small perturbations of the images.
Intersect these finitely many neighborhoods, separate the repeated
lines and impose the generic conditions of Proposition~\ref{prop:degree}.
The resulting open has the asserted property by parity. For eight
lines forget one specified entry in each view. Every eight-line
matching extends by matching the omitted entries together, and the
projection of a Euclidean open product-space subset is open.
\end{proof}

\section{Missing observations in three views}\label{sec:missing}
Duff et al.\ \cite{Visibility} distinguish camera-minimal problems
from minimal reconstruction problems for calibrated views with
prescribed visibility. Here we ask for uniqueness with uncalibrated
cameras. An alternative explanation may even change which lines were
visible together. This freedom matters for the necessity argument.

Fix $n\ge10$ and three views.
Delete individual projections from valid complete data, keeping at
least one observation of each line. Both the true and competing
explanations obey this requirement. Only $n$ and the observed sets
are supplied. In particular the visibility pattern can change between
explanations. Every completion must be valid even at deleted positions.
Let $m_i$ count the observations in view $i$ and put
\[
 N=m_1+m_2+m_3,\qquad D=3n-N,\qquad K=N-2n=n-D.
\]
Here $D$ counts deletions, with no replacements.

\begin{theorem}[Deletion limits]\label{th:missing}
For every fixed deletion pattern and generic generators over either
field, the camera triple is unique exactly when $D\le n-10$.
The full reconstruction, including assignments and deleted projections,
is unique exactly when $D\le\min(1,n-10)$.
\end{theorem}
\begin{proof}
Let $a,p,s$ count true lines appearing in three, two, one views,
respectively. Then
\[
              n=a+p+s,\quad D=p+2s,\quad K=a-s.
\]
Every competing partition of the observations into $n$ tracks with
$u$ triples has $u-K$ singletons. In particular $u\ge K$. If $u\ge10$,
Proposition~\ref{prop:ten} applied to every ten of its triples forces
all of them to be true triples and the cameras to be the true cameras.
This proves camera sufficiency.

\smallskip\noindent\emph{Why fewer forced triples allow other cameras.}
Suppose $K\le9$ and keep $h=\max(0,K)$ true triples. For each of the
other $a-h$ triples choose a distinct true singleton, possible since
$a-h\le s$. Split each such pair of tracks into two pairs, for example
\[
       (x_i,y_i,z_i),\ (x_j)\quad\longmapsto\quad
       (x_i,y_i),\ (x_j,z_i)
\]
after renaming views. Keep the original pairs and surplus singletons.
The number of world lines is unchanged. Using the original cameras
in this split could duplicate a third image. We choose different
cameras first.

For $h=9$ there is another camera class by Proposition~\ref{prop:degree},
also over $\RR$ by parity. For $h\le8$ the ordered $h$-track map
is dominant by projecting from nine tracks. Use the camera chart
\eqref{eq:trans} modulo the residual action, of dimension 18, and
$4h$ line variables. At a general generator its differential is
surjective by generic smoothness, giving a smooth local fiber of
dimension $18+4h-6h=18-2h$. Since each line is fixed by two images
at given cameras, the camera class moves. The same dimension is
available in a real neighborhood by the implicit function theorem.
For $h=0$ the cameras are simply free.

Fix the true cameras $\cC$, the retained lines and a general alternative
$\cC'$ as above. Vary the remaining true lines independently.
Every proposed pair varies freely, hence back-projects under $\cC'$
to a line avoiding the centers. We check distinctness of all projections.
\begin{itemize}
\item A prediction from a pair varies freely in the remaining image
and avoids any observation of a retained track. If it coincides with
another observed line outside the retained tracks, the corresponding
triple belongs to $X_{\cC'}$. A true triple varies densely in
$X_{\cC}\ne X_{\cC'}$, whereas a mixed triple varies densely in $H^3$.
Both coincidences are generically excluded.
\item Two predictions in the same image use four different observations
in the other two views. They vary independently since each true line
contributes at most two of these observations. The predictions thus
differ generically.
\item A remaining singleton allows a general line in its back-projection
plane. The plane generically avoids the other centers, so projection
from either of them restricts to a plane isomorphism. One can avoid
all earlier coincidences while choosing these lines successively.
\end{itemize}
\smallskip\noindent\emph{Choosing an alternative for general original data.}
We have varied the remaining true lines after fixing an alternative
camera triple. We must also obtain an alternative for a general fixed tuple of
original lines. Fix general retained generators and write $R$
for the irreducible parameter space of the remaining true lines.

For $h\le8$ let $F$ be the irreducible component of the normalized
retained-data fiber through the smooth true point. It has dimension
$d=18-2h>0$. On a dense open $F^\circ$ the cameras satisfy the
conditions of Lemma~\ref{lem:transfer}, the retained lines are
determined by two images and the camera class differs from the true
one. Indeed the first two properties hold at the true point and
they force any lift with the true cameras to be that point.
Let $Z\subset F^\circ\times R$ be the incidence of failures of the
open conditions just checked. For each $f\in F^\circ$ the fiber
$Z_f$ is contained in a proper closed subset of $R$. Hence
\[
 \dim\overline Z\le d+\dim R-1,\qquad
 \dim(\overline Z)_r\le d-1\quad\text{for general }r\in R,
\]
where the closure is in $F\times R$. The second bound follows by
projecting each component to $R$ and excluding the closures of
nondominant images. Thus a nonempty open subset of $F$ works for the
given remaining lines. For real generators, the component through
the smooth real point is invariant under conjugation. A small real
neighborhood of that point is Zariski dense in $F$ by local analytic
coordinates. It therefore contains real alternative cameras satisfying all the open conditions.

For $h=9$ use the finite set of alternative classes instead. Each
excludes only a proper closed subset of $R$ and their finite union
is still proper. At least one alternative is real for general real
generators by Proposition~\ref{prop:degree}.

These bounds hold over general retained generators. To see the
uniformity, form the incidence of eligible alternatives over the
retained generators in the same camera chart. Its fibers have dimension
at most $d$ for $h\le8$ by dominance and the general fiber dimension
theorem, and dimension zero for $h=9$. Adding the remaining lines
and imposing failure costs at least one dimension in either case.
Projecting to the full original generators therefore leaves failure
fibers of dimension at most $d-1$ in the first case and empty fibers
in the second, on a single dense open. This proves camera necessity
even when many true triples were originally present.

\smallskip\noindent\emph{Recovering the remaining lines.}
Assume $K\ge10$. A singleton leaves a two-dimensional family of lines
in a plane even with known cameras. If $s=0$, then $K=a$, so every
explanation must use exactly the $a$ true triples and pair the rest.
Let $b_{12},b_{13},b_{23}$ count the remaining pairs of each type and
$e_i=m_i-a$. The equations $e_i=\sum_{j\ne i}b_{ij}$, with
$b_{ij}=b_{ji}$, determine the three counts. At fixed true cameras
the remaining observations vary freely by Lemma~\ref{lem:two}.
Thus every partition into such pairs gives valid intersections and
distinct images generically. The number of partitions is
\begin{equation}\label{eq:pair}
          \frac{e_1!e_2!e_3!}{b_{12}!b_{13}!b_{23}!},
\end{equation}
by choosing the roles within each view and then matching the two
ends of each type. Distinct partitions give distinct unordered
completions. Indeed different candidate pairs predicting into the
same view have different general predictions. Vary an input exclusive
to one pair while keeping its partner fixed. The intersection line
varies in the fixed back-projection plane, which projects isomorphically
to the target image. These finitely many predicted values distinguish
the pairs.

For $p\ge2$ two pairs share a view and exchanging their observations
in that view gives a second partition. For $p=0,1$ the partition is
forced. Thus full uniqueness requires and suffices that $K\ge10$,
$s=0$ and $p\le1$, equivalently the stated bound.
\end{proof}

\begin{cor}[One deletion]\label{cor:deletion}
For view sizes $(n,n,n-1)$ full reconstruction is unique from $n=11$
onwards. With sizes $(10,10,9)$ there are
$36(10!)^2=474\,054\,819\,840\,000$ distinct completing lines over
$\CC$ for general data, or 36 if the assignments and the empty position
are specified. For $(12,12,10)$ there are two completions and just one
camera class, also for general real generators.
\end{cor}
\begin{proof}
For one deletion and $n\ge11$, any ten lines of the third image
identify their subsets in the first two images. Once the camera
triple is known all observed true triples can be found by transfer.
The remaining pair lifts uniquely. For $(12,12,10)$ use
\eqref{eq:pair} with $b_{12}=2$.

For $(10,10,9)$ fix an order in the first view. Permute all ten
entries of the second and all ten slots of the third, including a
blank. At each alignment the nine triples have 36 camera classes
and the remaining pair is general independently of them, so it
lifts validly for all candidates. Indeed the partial ordered map
is dominant onto $H^{29}$ by nine-track dominance followed by free
choice of the pair. Both $H^{29}$ and $V_{10,3}$ have dimension 58.
The exceptional closed subset of the latter outside the open of
complete unlabeled uniqueness has dimension at most 57. Its projection
by forgetting the chosen slot still has dimension at most 57.
Exclude all such projections for the finitely many alignments.
If two candidates supplied the same completing line, they would
then give the same complete unordered reconstruction by
Proposition~\ref{prop:ten}. Distinctness within the completed third
view identifies the blank, so the two candidates were identical.
\end{proof}

For instance, twelve true triples together with three singletons give
$n=15$ and $K=9$. One can recognize the twelve true triples and
still have a different explanation using only nine. This is why a
test based solely on counting the true complete tracks would give
the wrong camera threshold when visibility is unknown.

\section*{Formal verification in Lean}\label{sec:lean}

The proofs use Lean~4.36.0 and mathlib v4.36.0. The repository
contains build instructions and a guide to the declarations:
\begin{center}
\url{https://github.com/satoof2/unlabeled-line-reconstruction}
\end{center}
\newcommand{\leanproof}[1]{\href{https://github.com/satoof2/unlabeled-line-reconstruction/blob/4fe835708595c4daf1b071184c492e66c6dcc453/Unlabeled/#1.lean}{\texttt{#1}}}
The module names below link to the corresponding Lean sources at
revision \texttt{4fe8357}. All declarations are in the
\texttt{Unlabeled} namespace.

\paragraph{Reconstruction.}
For Theorem~\ref{th:main}, \leanproof{Complete} proves the
complete-view threshold over both fields and counts the realizable
matchings over $\CC$ below it. For Proposition~\ref{prop:degree},
\leanproof{DegreeComplete} counts the $36$ complex solutions for
general ordered data and checks simplicity by invertible derivatives
in normalized local coordinates. For Proposition~\ref{prop:real},
\leanproof{RealMatch} constructs nonempty Euclidean open sets in
real coordinates on which all matchings are realizable.
For Theorem~\ref{th:missing}, \leanproof{Missing} treats camera
uniqueness and full reconstruction separately.

\paragraph{Error correction.}
The genericity condition is imposed on the clean generator before
the adversary chooses any replacements. The modules
\leanproof{Errors}, \leanproof{LineErrors} and \leanproof{MixedErrors}
give the sharp world recovery thresholds for whole images, individual
lines and mixed errors, respectively (Theorems~\ref{th:errors}
and~\ref{th:line-errors} and Corollary~\ref{cor:mixed}).
Theorem~\ref{th:cameras} concerns a different question:
\leanproof{CameraDistance} bounds camera disagreement on a fixed world.

The module \leanproof{LabelCost} supplies the same cameras to both
explanations. For $n\ge9$, $b\ge1$ and $1\le c\le n$, the least
number of views for generic world recovery is $2b+2$ when labels
are supplied and $(n+1)b+2$ when each explanation assigns the
observations independently. Both lower bounds use inequivalent
worlds with identical cameras. The cost of unknown correspondence
is therefore $(n-1)b$ views.

\paragraph{Computation.}
The finite decoder in Section~\ref{sec:line-errors} is proved
correct in \leanproof{DecoderCorrect} for any oracle satisfying
\leanproof{DecoderOracle}. It must decide equality exactly and list
the solutions over the chosen field that are isolated after
complexification, even for degenerate systems.
The existence proof in \leanproof{OracleExistence} uses classical
choice. It gives neither an executable polynomial solver nor a
running-time bound. The formalization verifies the mathematical
results used in the proofs. It does not certify the Python programs
in Appendix~\ref{app:cert} or reproduce every individual example.

\section{Conclusion and open problems}
For $n\ge6$ free lines, $q_n$ complete views suffice to recover
the correspondence, world and cameras generically. The same number
controls resistance to whole-image errors. Two distinct worlds with general generators can
share $q_n-1$ views, and each additional pair of views
beyond $q_n$ protects the world against one more replacement.

Line substitutions separate world recovery from camera recovery.
For $n\ge9$ and $b\ge1$, the world threshold is $(n+1)b+2$ whether
the adversary may change one entry or every entry in a view.
Camera uniqueness depends on how many substitutions can occur
together. On a fixed general world, six observations from a general
view determine the camera. Five leave enough freedom to change cameras at
any prescribed set of indices up to the bound in
\eqref{eq:camera-distance}. Under unknown deletions the separation
can run in the opposite direction. In three views the cameras may
be unique even when several completions of the world are possible.

\paragraph{Geometry of the ambiguities.}
What are the sharp substitution thresholds for six, seven and eight
lines? For larger scenes, how many camera indices can vary across
all explanations of a single received sequence, and how far apart
can two special explanations be? Over the reals, determining the
possible fiber sizes beyond the open sets of Section~\ref{sec:real}
would refine the description of ambiguity below the threshold.

\paragraph{Visibility and computation.}
When $K=9$ and more than nine true triples survive, how many camera
classes can explain the observations? For four or five views,
overlapping triples impose compatibility conditions that could
sharpen the deletion bounds. A computational challenge is to exploit
such constraints to discard incorrect assignments before solving
the full reconstruction problem. A related question is how the
separation between competing assignments controls stability under
perturbations of the image lines.

\appendix
\section{Exact arithmetic certificates}\label{app:cert}
The accompanying Python files use the standard library. The checks
can also be reconstructed from the inputs here. Modular computations
use $p=1\,000\,003$, verified prime by trial division. The use of
residues is one-sided throughout. Zero identities required for real
examples are checked over the integers. Indices for minors and matrix
entries below start at zero.

\subsection{Two lifts for six lines}
In \texttt{anc/six.py} the rows for $A$ are those of
Proposition~\ref{prop:six}, and the rows for $B$ span their orthogonal
complements under the coordinate pairing. The nine $B$ cameras solve
the incidence systems over $\mathbb Q$. For reproducibility
the following array gives their entries in row-major order, one camera
per row.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{rrrr|rrrr|rrrr}
0&0&407&0&33&360&154&-1092&-396&-1212&-220&1560\\
0&0&56&-80&-5&12&7&-132&-48&-16&0&0\\
0&0&418&1364&-7&12&-1102&-3534&12&-8&1160&3720\\
0&0&1&2&-28&48&-77&78&48&-32&0&0\\
0&0&8&-64&-6&11&0&0&26&5&28&-48\\
0&0&220&-220&117&-127&105&-180&-386&-84&-70&120\\
0&0&5920&-11840&211&-1317&640&-7680&-4863&-439&1200&-14400\\
0&0&48&16&13&-3&8&-96&-66&-106&-8&96\\
0&0&20&-60&-23&54&-15&-10&54&68&150&100
\end{array}
\]}
Check rank three, nonzero pairwise nonproportional projected lines
in each view, and proportionality across the lifts at corresponding
positions. For each lift separately use the raw cross products in
\eqref{eq:jac}. The 108 rows are ordered by view, line and basis vector.
Use 108 camera entries followed by 48 basis entries in line, vector,
coordinate order. Eliminate rows in order, reducing against each
previous normalized row in pivot order, then using the leftmost
nonzero residual entry as the next pivot. Both matrices have 108
pivots, with products $177120$ and $67331$ modulo $p$. For the extra
view check all $6!$ determinants for $B$ modulo $p$ by the same
elimination.

\subsection{Conormal computations}\label{app:conormal}
The files \texttt{seven.py} and \texttt{eight.py} use the first two
coordinate two-planes followed by row bases $[I_2\mid T]$ with
\[
 T=I_2,\quad\diag(2,5),\quad
 \begin{pmatrix}7&3\\1&11\end{pmatrix},\
 \begin{pmatrix}4&-2\\8&9\end{pmatrix},\
 \begin{pmatrix}6&3\\-7&2\end{pmatrix},\
 \begin{pmatrix}8&4\\9&13\end{pmatrix}.
\]
Omit the last matrix for seven lines. Use as variables the diagonal
entries, the three free entries of the next matrix in row order
(the lower left is fixed), then the full remaining matrices in row
order. Append the camera variables in order of view. The first eleven
row-major entries of each camera are given below and entry twelve is
one. Omit the last row for eight lines.
\[
\begin{array}{rrrr|rrrr|rrr}
2&3&5&7&11&13&17&19&23&29&31\\
2&7&4&1&8&3&6&5&9&2&6\\
1&5&6&4&2&-3&2&8&-2&6&7\\
1&-3&3&7&1&2&-1&6&9&7&3\\
4&5&1&2&-2&1&3&9&1&4&6
\end{array}
\]
Use reduced echelon kernel bases with free coordinates set successively
to standard vectors in increasing order, applying the same convention
to transposes for left kernels. The ranks of $J_{m-1},J_m$ are
$(56,68)$ and $(48,61)$, respectively. The bordered determinants
$\det[J_m\ E]$ are $226526$ and $882741$.

For the four-view calculation in Appendix~\ref{app:one-charge},
take the $64\times61$ matrix $J_4$ for eight lines. Delete rows
$2i,2i+1$ for each $0\le i<32$ in turn. All 32 resulting ranks
are 61 modulo $p$, as checked in \texttt{eight.py}. The image
coordinate change $U$ in Lemma~\ref{lem:tests} is invertible
within each pair of rows, so this deletes precisely one image
line from the differential. The nonzero minors certify dimension
61 for the general partial image, the maximum allowed by the
dimension of the complete image.

For test (A) take last-camera directions $0,4$ for seven lines and
$0,4,8$ for eight. Flatten $\dot R K$ in row order. The indicated
columns of the resulting matrix have determinants
\[
\begin{array}{c|c|r}
 n&\text{columns}&\det\bmod p\\\hline
 7&0,12&775314\\
 8&0,1,13&692652
\end{array}
\]
For eight lines the top left two-by-two minor of the first unflattened
matrix is $758919$. For test (B), the top left entry in
\eqref{eq:pencil} for seven lines is $747319$. For eight lines take
columns $(0,4,8)$ and row triples
$(0,1,2),(0,1,3),(0,1,4),(0,2,3)$.
Using one minor per row, evaluation at $(1,0),(1,1),(1,-1),(0,1)$
gives
\[
 \begin{pmatrix}
299041&765004&388552&129736\\
466432&5604&411661&152058\\
231352&454851&187808&663404\\
755634&169993&665778&451324
 \end{pmatrix},\qquad \det\equiv947358\pmod p .
\]
The independence test concerns the polynomials themselves. Merely
checking rank at four parameter values would not suffice.

\subsection{Nine lines}
The file \texttt{nine.py} expands the coefficients in
\eqref{eq:36} by the binomial theorem and verifies the integer example
of Proposition~\ref{prop:real}. For $B$ use equations
$z_3(By)_j-z_j(By)_3=0$, $j=1,2$ in one-based notation.
For the full determinant use the residual
$Px_i-\alpha_iQy_i-\beta_iRz_i$ in track and coordinate order.
Columns are the free entries of $L,u,B,v$ in row order followed by
the pairs $\alpha_i,\beta_i$. Determinants are computed by fraction-free
elimination.

\subsection{Examples at the line-error boundary}\label{app:line-examples}
The script \texttt{anc/line\_errors.py} checks the equality
construction in Section~\ref{sec:line-errors} for
\[
 (n,b,t)\in\{(9,1,0),(9,1,1),(9,2,0),(10,1,0),(12,2,2)\}.
\]
These give $11,13,21,12,31$ views, respectively, one below each
threshold. The first camera drops the fourth coordinate. Increasing
the fourth entry of one basis vector of the last line by one preserves
its first projection. The script checks that the multisets of ordered
four-line ratios $\rho_{ijkl}$ differ between the two worlds, proving
inequivalence under any renaming. It checks clean validity, equality
of the received multisets, and both sets of budgets. In the prefix,
the new projections back-project to planes containing $X$ by exact
integer incidence, and a nonzero minor modulo $p$ shows that two
of these planes are distinct.

\subsection{Examples of camera disagreement}\label{app:camera-examples}
The file \texttt{anc/camera\_errors.py} implements the
interval construction of Theorem~\ref{th:cameras} for
Table~\ref{tab:camera-distance}. For each positive entry it keeps
five projections per changed camera and solves the corresponding
ten equations over $\mathbb Q$. It checks validity, exactly five
shared projections, the received image and both charge sets, including
the budgets across views. The unaltered views are also generated.
\section{Alignment when each line can be charged once}\label{app:one-charge}

We prove the remaining step in Lemma~\ref{lem:partial-three} for
$b=1$ and $m=m_0=n+2$. Our goal is to align $n-2$ lines. Keep
the notation of Section~\ref{sec:line-errors}, with the $d_j$ in
increasing order. Write
\[
 z=\#\{j:d_j=0\},\qquad g=\#\{j:d_j\le2\},\qquad
 u=\#\{j:d_j\le3\}.
\]
We use only $\sum d_j\le2n$ and $E\ge4$ from \eqref{eq:survivors}
to choose the initial views. In particular we allow $d_j=n$.

\subsection{Aligning all but three lines}

Suppose no such alignment exists. Every view counted by $u$ has
at least $n-3\ge6$ matched pairs and its matching fails to be an
alignment. For $D=d_1+d_2+d_3\le3$, the three-view estimate
\eqref{eq:three-rank} gives a contradiction if $u-3>2D$.
We check where this test suffices.

\smallskip\noindent\emph{At least two zeros.}
The third entry is at most two, since otherwise the last $n$
entries would sum to at least $3n$. There are at most
$\lfloor n/2\rfloor$ entries of size four or more, so
$u-3\ge n-1-\lfloor n/2\rfloor\ge4$. This suffices if $D\le1$.
If $D=2$, the budget forces the last $n$ entries all to be two,
so $u-3=n-1>4$.

\smallskip\noindent\emph{One zero.}
Since $E\ge4$ there are at least two ones and $D=2$. Allocating
one unit to each positive entry leaves at most $n-1$ units, and
each entry above three needs at least three more. Hence
$u-3\ge n-1-\lfloor(n-1)/3\rfloor>4$.

\smallskip\noindent\emph{No zeros.}
Now at least four entries are ones, so $D=3$. The same count gives
$u-3\ge n-1-\lfloor(n-2)/3\rfloor$, which exceeds six for $n\ge10$.
For $n=9$ only $u=9$ remains. Nine positive entries and two entries
of at least four use at least 17 of the 18 units. Thus the only
possible sorted lists, with exponents denoting repetitions, are
\[
                  (1^9,4,4),\qquad (1^9,4,5),\qquad (1^8,2,4,4).
\]

\paragraph{Four views in the exceptional case.}
Choose four views with $d_j=1$. We claim their true partial image
has dimension $R\ge61$. Temporarily drop a true label missing most
often, say $a$ times, $1\le a\le4$. Among the other eight lines
there are $4-a$ missing entries. The complete four-view image of
these eight lines has dimension 61 by Lemma~\ref{lem:tests}.
If $a\ge2$, forgetting the entries loses at most $2(4-a)$ dimensions.
With the other lines and cameras fixed, restoring the dropped line
adds $2(4-a)$ dimensions since its images in at most two views
vary freely by Lemma~\ref{lem:two}.

If $a=1$, there are three missing entries on the eight lines.
Forgetting the first retains dimension 61 by the calculation in
Appendix~\ref{app:conormal}. The other two deletions leave dimension
at least 57. The dropped line is seen in three views, and varying
it adds at least four dimensions from any two. This proves the
claim in all cases.

Any two of the four views share at least seven competitor labels.
In \eqref{eq:camera-cost} we now have
\[
          4n+11s-15-R\le36+44-15-61=4,\qquad r=u-4=5.
\]
This gives the required contradiction and proves the existence
of an alignment of $n-3$ lines.

\subsection{Reducing the number of free lines to two}

Suppose the maximum is $n-3$. Fix an alignment of that size and
use it to set the competing coordinates. Call the three remaining
competitor lines free. Every view counted by $g$ has at least $n-2$
pairs and its matching cannot be an alignment.

If $z\ge2$, use two complete matchings. At least six fixed competitor
lines occur in each, so both cameras are the true ones. Two
back-projection planes determine each free line. For a repeated
true label the planes are distinct by generality, and for different
labels they cannot coincide because the true lines are skew. This
leaves finitely many candidates. Since
$g\ge n+2-\lfloor2n/3\rfloor>2$, an additional view excludes them
by the ten-dimensional bound of Section~\ref{sec:line-errors}.

Assume $z\le1$. At least three views have $d_j\le1$ by $E\ge4$.
Each includes two or three free labels in its matching. Choose two
views with the same number of free labels. Allocating one unit to
each positive entry leaves at most $n-1$ units. Each entry above
two requires at least two further units, so
\[
                   g-2\ge n-\lfloor(n-1)/2\rfloor>4 .
\]
It suffices to bound the family of competing worlds left by these
two views by four dimensions. The other $g-2$ true cameras then
exclude it. The chosen competing cameras have distinct centers
because their matchings share at least $n-2$ competitor labels.

\paragraph{Two free labels in each matching.}
All fixed labels occur, so both cameras are the true ones.
An unobserved free line has four parameters, a line observed once
has two in its back-projection plane and a line observed twice is
fixed by intersection as above. The four observations thus leave
at most $12-2\cdot4=4$ parameters.

\paragraph{Three free labels in each matching.}
There are at least $n-4\ge5$ fixed labels in each matching.
The five-observation argument in Section~\ref{sec:line-errors}
leaves at most one parameter per camera. For each free line compare
its two back-projection planes. If they differ the line is determined.
If they coincide it has at most two parameters. At most one
coincidence therefore leaves at most $2+2=4$ parameters. Three
coincidences are impossible. All three planes would contain the
second center, so three distinct specified image lines in the
first view would pass through its image. General true image lines
have no such concurrence, as also follows from five-image dominance.

It remains to handle two coincidences. Fix the true world and only
the first true camera for now. For each choice of the first competing
camera in its at most one-dimensional family, the two corresponding
planes in that view intersect in a specified line. The second
competing center must lie on it. A center on this line contributes
one parameter and a camera with prescribed center contributes eight,
the dimension of $\PGL_3$. Thus the family of pairs has dimension at
most ten before imposing the second image data. Map it to the
second camera's projections of five specified fixed lines. The
five target observations from the independent second true camera
are general in a space of dimension ten. Components with smaller
image are excluded, and on any dominant component the general
fiber is zero-dimensional. Thus the camera pair has no parameters
left. The two coincident plane pairs contribute at most four in
total. This finishes the bound and proves the alignment of at
least $n-2$ lines used in Lemma~\ref{lem:partial-three}.

\begingroup
\small\raggedright

\endgroup
\end{document}